\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.3in,textheight=9in,
  hcentering,top=1.0in,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,microtype,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdftitle={Axisymmetrization of the Two-Dimensional Lamb-Oseen Vortex in Gaussian L2: A Three-Fourths Stability Threshold and Matching Quadratic Obstruction},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Two-dimensional Navier-Stokes equations, Lamb-Oseen vortex, axisymmetrization, enhanced dissipation, nonlinear stability threshold, quadratic obstruction},
  pdfkeywords={Lamb-Oseen vortex, axisymmetrization, enhanced dissipation, Gaussian L2 space, resolvent estimate, nonlinear stability threshold, quadratic obstruction}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\sK}{\mathscr{K}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \vspace*{-1.8em}
    \parbox{0.94\linewidth}{\centering\Large\bfseries\@title\par}\par
    \vspace{0.7em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{0.35em}
    \@date
  \end{center}}
\makeatother

\title{Axisymmetrization of the Two-Dimensional Lamb--Oseen Vortex in Gaussian \texorpdfstring{$L^2$}{L2}: A \texorpdfstring{$\nu^{3/4}$}{3/4-Power} Stability Threshold and Matching Quadratic Obstruction}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-03}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
For small viscosity we prove uniform nonlinear asymptotic stability of the two-dimensional Lamb--Oseen vortex of unit circulation in Gaussian $L^2$ for real perturbations with zero mass, zero first moments and $\|\omega_0\|_X \le c_*\nu^{3/4}$. No angular regularity is required. The slowest linear decay occurs in the far field, but packets in the core give a matching lower bound for the quadratic response. Weighted resolvent and spacetime estimates retain the local shear and give enhanced decay in every nonradial mode. Near the origin a second harmonic generates a fourth harmonic by self-interaction, showing that the threshold is sharp for uniform quadratic approximation. The optimal radius for stability alone remains open.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

The perturbations of a Lamb--Oseen vortex that persist the longest need not produce the largest velocities. Far from the centre the shear is weak, but so is the velocity induced by a packet of fixed Gaussian norm: the weight allows very little vorticity at such radii. A global decay estimate alone does not distinguish this packet from one near the centre.

Gallay~\cite{Gal18} proved enhanced axisymmetrization for perturbations of size $\nu^{5/6}/\log(1/\nu)$ in the Gaussian vorticity norm. We increase the admissible amplitude by a factor $\nu^{-1/12}\log(1/\nu)$. For each $m \ne 0$ the rate of decay is of order $\Lambda_m = |m| + (|m|/(8\pi\nu))^{1/3}$ in similarity time $\tau = \log(1+\nu t)$, with constants independent of the mode and the viscosity. To estimate the nonlinear term we use a spatially weighted $D_m^* \to D_m$ resolvent bound. The local shear contributes the term $b^{2/3}M(r)^2$ defined below. In the core this gives a factor $\nu^{1/4}$ in the velocity estimate.

The flatness of the angular velocity at the origin also limits the decay. On the unit disk a bound with the physical decay factor $e^{-c\nu^{1/3}|m|^{2/3}t}$ fails at fixed nonzero angular frequency, even with a polynomial loss in the inverse viscosity. We construct core packets whose interaction persists over a fixed fraction of their observation time. In physical amplitude units the quadratic term of the solution map satisfies $\|Q_\nu^X\|_{X\times X\to\cY} \asymp \nu^{-3/4}$. Thus $3/4$ is the sharp exponent for a quadratic error bound on the scale of the data.

Differential rotation winds nonradial perturbations into thin filaments well before the diffusive time $\nu^{-1}$. Radial perturbations alone do not undergo this shearing. Beyond the qualitative convergence theorem of Gallay and Wayne~\cite{GW05}, we want to know how this acceleration of diffusion depends on the location of a packet in the Gaussian space $X$.

Consider an angular mode $m \ne 0$ with $b = |m|/(8\pi\nu) \gg 1$. At similarity radius $r = |\xi|$ the angular velocity is proportional to $\sigma(r) = (1 - e^{-r^2/4})/(r^2/4)$.

Near the centre ($r \le 1$) the profile satisfies $1 - \sigma(r) \sim r^2/8$. For fixed angular frequency, radial diffusion $\ell^{-2}$ balances the variation $b\ell^2$ in angular frequency at the scale $\ell = b^{-1/4}$. The observation time is of order $b^{-1/2}$ (physical time of order $\nu^{-1/2}$). The square root of the similarity time gives the $\nu^{1/4}$ velocity gain in Gaussian $L^2$ and hence the amplitude $\nu^{3/4}$.

In the far field ($r \gg 1$), $|\sigma_r| \sim 8 r^{-3}$. Gaussian conjugation introduces a confining potential of order $r^2$. For a packet of width comparable to the reciprocal radius, radial diffusion has the same order. Balancing confinement $R^2$ against the resulting frequency variation $b R^{-4}$ gives $R \asymp b^{1/6}$ (or $R \asymp |m|^{1/2}$ when angular diffusion dominates). Here the inverse observation time is only of order $\Lambda_m = |m| + b^{1/3}$.

If we use the minimum $\Lambda_m$ of the dissipation scale everywhere, we lose the extra factor $\nu^{1/12}$ in the velocity estimate and obtain at best the $\nu^{5/6}$ scale. Retaining the radial dependence gives $\|\omega_0\|_X \le c_*\nu^{3/4}$ without a logarithmic loss. We shall see that the two families of packets account separately for the optimal rate $\Lambda_m$ and the perturbative exponent $3/4$.

\subsection{Normalization and main theorems}\label{subsec:setup}

We use unit circulation and unit initial diffusion length, with $0 < \nu \le \nu_0$. It is convenient to keep track of two amplitudes, the physical one and the one obtained after scaling viscosity to unity. We write $\nabla^\perp = (-\partial_2, \partial_1)$, $K(z) = z^\perp/(2\pi |z|^2)$ for the Biot--Savart kernel, and $v[w] = K * w$ for the induced velocity. The Gaussian profile and the vorticity space are
\[
  G(\xi) = (4\pi)^{-1} e^{-|\xi|^2/4}, \qquad
  g(\xi) = e^{-|\xi|^2/8}, \qquad
  X = L^2\bigl(\R^2;\, G(\xi)^{-1}\,d\xi\bigr).
\]
The self-similar background vorticity and velocity are $\Omega(t,x) = L^{-2}G(x/L)$ and $U = v[\Omega]$, with similarity variables and circulation parameters
\[
  L = (1 + \nu t)^{1/2}, \qquad
  \xi = x/L, \qquad
  \tau = \log(1 + \nu t), \qquad
  \alpha = \nu^{-1}, \qquad
  a = \frac{\alpha}{8\pi} = \frac{1}{8\pi\nu}.
\]
For a vorticity perturbation $\omega(t,x)$ around $\Omega(t,x)$, we set
\[
  \omega(t,x) = \nu L^{-2} w(\tau,\xi), \qquad
  W(\tau,\xi) = L^2 \omega(t, L\xi) = \nu w(\tau,\xi),
\]
so $W(0) = \omega_0$. For circulation $\Gamma > 0$, changing time to $\Gamma t$ and viscosity to $\nu/\Gamma$ and dividing vorticity by $\Gamma$ reduces the problem to $\Gamma = 1$. A reflection combined with a change of sign of the vorticity treats negative circulation.

Let $P_m$ denote the angular Fourier projection onto mode $m \in \Z$, with radial coefficient $(2\pi)^{-1}\int_0^{2\pi} e^{-im\theta} w(r,\theta)\,d\theta$, and write $P_{\ne} = I - P_0$. For $n = |m| \ge 1$, put
\[
  b = a n, \qquad \Lambda_m = n + b^{1/3}, \qquad \Lambda_0 = 0.
\]
Whenever $b$ appears in a single-mode estimate below, it denotes that mode's parameter $a|m|$. Throughout the paper, implicit constants in $\lesssim$ and $\asymp$ are absolute unless subscripts indicate parameter dependence.

\begin{theorem}[Uniform nonlinear stability and global decay]\label{thm:nonlinear}
There exist absolute constants $c_*, c, C, \nu_0 > 0$ such that for all $0 < \nu \le \nu_0$ and every real-valued $\omega_0 \in X$ satisfying
\begin{equation}\label{eq:data-smallness}
  \int_{\R^2} (1, x_1, x_2)\,\omega_0(x)\,dx = 0, \qquad
  \|\omega_0\|_X \le c_* \nu^{3/4},
\end{equation}
there is a unique global solution in the energy class specified below. The solution preserves the zero mass and first moments, and for every $t \ge 0$ (with $\tau = \log(1+\nu t)$),
\begin{equation}\label{eq:nonlinear-decay}
  \|W(\tau)\|_X \le C e^{-\tau} \|\omega_0\|_X, \qquad
  \biggl(\sum_{m \ne 0} e^{2c\Lambda_m \tau} \|P_m W(\tau)\|_X^2\biggr)^{1/2}
  \le C \|P_{\ne} \omega_0\|_X.
\end{equation}
\end{theorem}

The moment conditions in~\eqref{eq:data-smallness} remove the two infinitesimal translations, not the entire harmonics $m = \pm 1$. No angular regularity beyond $X$ is assumed. For fixed $m \ne 0$, the elementary bounds $s/2 \le \log(1+s) \le s$ for $0 \le s \le 1$ give a physical decay rate of order $\nu^{2/3}|m|^{1/3}$ on $0 \le \nu t \le 1$. The corresponding rate for arbitrary modes is $\nu\Lambda_m$ for $m \ne 0$. For longer times we keep the similarity clock in~\eqref{eq:nonlinear-decay}, which applies for all $t \ge 0$.

To distinguish the two radial scales in the linear estimate we first remove the Gaussian from the measure. We put $f = w/g$, write $H = L^2(\R^2;\, d\xi/(2\pi))$ with inner product linear in the first slot, and introduce the energy norm and shear weight
\[
  \|f\|_V^2 = \|\nabla f\|_H^2 + \|(1 + r^2)^{1/2} f\|_H^2, \qquad
  M(r)^2 = (1 + r^{-4/3})\bigl(-r\sigma_r(r)\bigr), \qquad
  \sigma(r) = \frac{1 - e^{-r^2/4}}{r^2/4},
\]
where $r = |\xi|$. Here $H$ and $V$ denote the ambient spaces. For the normalized perturbation problem we restrict to the moment-free subspaces
\[
  H^\circ = \bigl\{f \in H : \langle f, g\rangle = \langle f, \xi_1 g\rangle = \langle f, \xi_2 g\rangle = 0\bigr\},
  \qquad
  V^\circ = H^\circ \cap V,
\]
and write $H_m = P_m H^\circ$, $V_m = P_m V^\circ$ with the inherited norms. In a single mode we often omit the circle and the index $m$. Duals consist of continuous conjugate-linear functionals on the indicated subspace, with the operator norm and the corresponding $H$ space as pivot. Multiplication by a weight need not preserve the moment conditions: in expressions such as $u \mapsto Mu$ we take the ambient norm unless a projection is indicated. For $m \ne 0$ the dissipation norm is
\begin{equation}\label{eq:Dm-norm}
  \|u\|_{D_m}^2 = \|u\|_{V_m}^2 + b^{2/3}\|Mu\|_H^2, \qquad D_0 = V_0.
\end{equation}
The same norms will be used in the unitary logarithmic radial coordinate of Section~\ref{sec:reduction}. We denote by $H_{\alpha,m}$ the linearized operator with the sign convention of~\eqref{eq:modal-eq}.

\begin{theorem}[Spatially weighted resolvent and forced evolution]\label{thm:linear}
There exist absolute constants $c, C > 0$ such that for every $a \ge 1$, $m \ne 0$, $\lambda \in \R$, and $F \in D_m^*$,
\begin{equation}\label{eq:resolvent-Dm}
  \|(H_{\alpha,m} - i\lambda)^{-1} F\|_{D_m} \le C \|F\|_{D_m^*}.
\end{equation}
Moreover, for every $a \ge 1$, $m \in \Z$, $0 < T < \infty$, $u(0) \in H_m$, and $F \in L^2(0,T; V_m^*)$, the energy solution of $(\partial_\tau + H_{\alpha,m})u = F$ satisfies
\begin{equation}\label{eq:spacetime-Dm}
  \sup_{0 \le s \le T} \|e^{c\Lambda_m s} u(s)\|_{H_m}
  + \|e^{c\Lambda_m \cdot} u\|_{L^2(0,T; D_m)}
  \le C\Bigl(\|u(0)\|_{H_m} + \|e^{c\Lambda_m \cdot} F\|_{L^2(0,T; V_m^*)}\Bigr),
\end{equation}
with $c, C$ independent of $m, a, \lambda$, and $T$.
\end{theorem}

The energy class in Theorem~\ref{thm:nonlinear} consists of distributional solutions of the conjugated equation with the prescribed initial value and $f \in C([0,T]; H) \cap L^2(0,T; V)$ for every $T > 0$. Uniqueness requires no decay assumption on a competing solution. The two scales discussed above enter~\eqref{eq:Dm-norm} through the asymptotics $M(r)^2 \asymp r^{2/3}$ as $r \to 0$ and $M(r)^2 \asymp r^{-2}$ as $r \to \infty$.

Both the localization and the powers in these estimates can be tested on individual packets. On each annulus $I_R = (R/2, 2R)$ and in each mode $m \ne 0$, the integrated observation time and the norm of the resolvent localized on both sides are of order $D^{-2} = (1 + R^2 + n^2/R^2 + b^{2/3}M(R)^2)^{-1}$. At $R = \sqrt{\Lambda_m}$ this shows that $\Lambda_m$ is optimal up to constants for a uniform exponential estimate in $X$. Linearization at zero gives the same restriction for real nonlinear solutions on balls of arbitrarily small positive radius.

Inside $r \le 1$ the sharp observation time is $a^{-1/2}$ for fixed $m \ne 0$. This rules out uniform physical decay of the form $C\nu^{-N}e^{-c\nu^{1/3}|m|^{2/3}t}$ even for data supported on the unit disk and measured in weighted $H^1$, however small the positive data radius is taken.

The matching $\nu^{-3/4}$ bound for the quadratic term has a different origin. Two packets in the core undergo a resonant $2 + 2 \to 4$ interaction. For the exact linear evolutions of the inputs, the quadratic solution operator $Q_\nu^X$ satisfies $\|Q_\nu^X\|_{X \times X \to \cY} \asymp \nu^{-3/4}$, with the lower bound already on real diagonal inputs. The exponent $3/4$ therefore concerns approximation by the linear flow with a quadratic error. Whether real solutions remain uniformly stable beyond $O(\nu^{3/4})$ without such an approximation is open.

\subsection{The choice of radial displacement}\label{subsec:outline}

The desired weight $b^{2/3}M(r)^2$ is comparable to $(b|\sigma_r|)^{2/3}$. In logarithmic radius $x = \log r$ a translation in $x$ by $h$ changes the rotation frequency by about $bh(-\partial_x\sigma)$ in magnitude. Replacing the translate by the original function in a quadratic form costs a derivative, and the energy controls $r^{-1}\partial_x$. Balancing $bh^3(-\partial_x\sigma)$ against $r^{-2}$ prescribes the displacement $h \asymp b^{-1/3}(1 + r^{-4/3})$. This displacement becomes $O(1)$ at $\ell = b^{-1/4}$, just where angular diffusion suffices by itself.

A differential multiplier with this displacement would also differentiate the diffusion term. Instead we cut off the displacement using $p_b = p\chi(r/\ell)$ and let $U_t$ be the associated unitary flow on $L^2(dx)$. The difference $P = (U_1 - U_{-1})/2$ is bounded and skew-adjoint. The contribution of $A$ can now be estimated directly by $\|u\|_V^2$.

The remaining difficulty is the nonlocal part of the rotation operator for $n \ge 2$. Its normalized commutator is small at high frequencies ($O(n^{-1})$ for $n \ge N$). In each of the remaining modes it has a noncompact convolution limit $R_n^-$ as $x \to -\infty$, with Fourier multiplier strictly above $-2/3$. Subtracting this limit on the left half-line leaves a finite family of compact operators $\cK_n$ independent of $b$. The absence of weighted inviscid eigenfunctions allows us to absorb $\cK_n$. In the time Fourier transform the factor $(1 + |\eta|/b)^{-2}$ is integrable, which is needed for the two endpoint terms.

The passage from~\eqref{eq:resolvent-Dm}--\eqref{eq:spacetime-Dm} to the nonlinear estimate uses the core bound $r^{-2} + b^{2/3}r^{2/3} \gtrsim b^{1/2}$. It gives $\|v_m\|_\infty \lesssim a^{-1/4}|m|^{-3/4}\|f_m\|_{D_m}$ for every $m \ne 0$, with a separate integral estimate for $m = \pm 1$. The factor $|j|^{-3/4}$ is square summable over $j \ne 0$, and the weights $e^{c\Lambda_m\tau}$ are submultiplicative under mode addition. Thus the angular convolution costs no derivative in Gaussian $L^2$.

\subsection{Earlier work}\label{subsec:literature}

Gallay and Wayne~\cite{GW05} proved convergence to the Oseen vortex family for integrable vorticity at arbitrary circulation Reynolds number, with quantitative rates under additional localization. In the normalized Gaussian space $X$, Gallay~\cite[Theorem~1.3]{Gal18} obtained enhanced axisymmetrization under the condition $\|w_0 - \alpha G\|_X \le C(1 + |\alpha|)^{1/6}/\log(2 + |\alpha|)$ in $w$-units, with nonradial rate $\kappa(1 + |\alpha|)^{1/3}/\log(2 + |\alpha|)$ in $\tau$. Multiplication by $\nu$ gives the physical threshold $\nu^{5/6}/\log(1/\nu)$. Theorem~\ref{thm:nonlinear} improves this sufficient amplitude by $\nu^{-1/12}\log(1/\nu)$ to $c_*\nu^{3/4}$ ($c a^{1/4}$ in $w$-units) and gives the mode-dependent rate $\Lambda_m$ without a logarithm.

Li, Wei, and Zhang~\cite{LWZ20} proved the sharp global pseudospectral bound with exponent $1/3$ in similarity units and the asymptotic spectral lower bound with exponent $1/2$. We use their first-mode wave operator, giving the proof and weighted estimates in Lemma~\ref{lem:first-mode}. Their large-radius first-mode packets~\cite[\S4.4]{LWZ20} occur at $R \asymp b^{1/6}$. Combining~\cite{LWZ20} with Wei's quantitative Gearhart--Pr\"uss theorem for $m$-accretive operators~\cite[Theorem~1.3]{Wei21}, Donati and Gallay~\cite[Proposition~4.1]{DG26} obtained the global homogeneous linear decay estimate without a logarithm. Their spatially weighted estimate~\cite[Proposition~4.3]{DG26} has a logarithm and assumes stronger initial localization. Here it is the $D_m^* \to D_m$ resolvent bound and the corresponding forced estimate, retaining $b^{2/3}M(r)^2$, that give the nonlinear threshold $\nu^{3/4}$.

For two-dimensional Taylor--Couette flow, An, He, and Li~\cite{AHL24} improved the transition threshold using weighted norms; see~\cite[Remark~1.9]{AHL24} for the differences with the Oseen vortex. For three-dimensional Oseen filaments, Li, Zhang, and Zhang~\cite[Theorem~1.1]{LZZ25} proved nonlinear asymptotic stability with spectral exponent $1/2$ in anisotropic spaces $B_z(Y)$, with smallness $\varepsilon(\alpha)$ and prefactor $C_\alpha$ depending on circulation. A spectral abscissa alone does not bound transients uniformly in circulation. In a smooth exterior domain with no-slip boundary conditions, Goel~\cite[Theorem~1.1]{Goe27} obtained convergence to the Lamb--Oseen vortex at arbitrary real circulation in finite-energy velocity norms and scaled $L^p$ norms for $2 \le p < \infty$, without a rate.

\subsection{Order of the proofs}\label{subsec:org}

Sections~\ref{sec:reduction}--\ref{sec:proof-thm2} give the linear estimates. We treat the first harmonics before constructing the commutator, so that the nonlocal part need only be estimated for $n \ge 2$. Section~\ref{sec:nonlinear} proves nonlinear stability and derives the expansion at zero. Sections~\ref{sec:linear-obstructions} and~\ref{sec:quadratic-obstruction} use its first two coefficients to test the decay rate and to prove the $\nu^{-3/4}$ lower bound, respectively.

\section{Similarity variables and the energy identity}\label{sec:reduction}

Two changes of variables serve different purposes. The first makes the background vortex stationary, and the second turns diffusion into a self-adjoint oscillator. We keep the moment constraints explicit, since the oscillator has three eigenvectors below the decay rate in~\eqref{eq:nonlinear-decay}.

\subsection{The equation in angular modes}\label{subsec:modes}

The similarity coordinates $L = (1+\nu t)^{1/2}$, $\xi = x/L$ and $\tau = \log(1+\nu t)$ satisfy $L'/L = \nu/(2L^2)$, $\xi_t = -\nu\xi/(2L^2)$ and $\tau_t = \nu/L^2$. Since the Biot--Savart kernel scales as $K(Lz) = L^{-1}K(z)$, the substitution $\omega(t,x) = \nu L^{-2}w(\tau,\xi)$ in the vorticity equation about $\Omega(t,x) = L^{-2}G(x/L)$ gives
\[
  w_\tau = \bigl(\Delta + \tfrac12 \xi\cdot\nabla + 1\bigr)w
  - \alpha\bigl(v[G]\cdot\nabla w + v[w]\cdot\nabla G\bigr)
  - v[w]\cdot\nabla w.
\]
Indeed, $G$ solves the stationary equation in these variables: $\nabla G = -\xi G/2$ and $v[G]$ is tangential. To compute its angular velocity, recall that $(2\pi)^{-1}\log|z|$ is the fundamental solution of the Laplacian. Integration by parts outside a disk of radius $\epsilon$ gives the circular mean from the normal derivative and an error $O(\epsilon|\log\epsilon|)$ from the other boundary term. For a radial vorticity $h(r)$ the streamfunction satisfies $(r\psi_r)' = rh$, whence $v_\theta[h](r) = r^{-1}\int_0^r s h(s)\,ds$. In particular, $v_\theta[G](r)/r = \sigma(r)/(8\pi)$.

Conjugation by $g(\xi) = e^{-|\xi|^2/8}$, that is, $w = gf$, removes the first-order drift since $\nabla g = -\xi g/4$. With our choice of angular measure we have $\|w\|_X = \sqrt{8}\pi\|f\|_H$. The equations for the Fourier coefficients are
\begin{equation}\label{eq:modal-eq}
  \partial_\tau f_m + H_{\alpha,m} f_m = P_m N(f,f), \qquad
  H_{\alpha,m} = A_m + i\sgn(m) b B_n,
\end{equation}
where the imaginary term vanishes at $m = 0$, $A_m$ is the restriction to angular mode $m$ of
\[
  A = -\Delta + \frac{r^2}{16} - \frac12,
\]
and the bilinear term $N(f,h) = -g^{-1}\divg(v[gf]\,gh)$ is interpreted weakly through the pairing
\begin{equation}\label{eq:weak-N}
  \langle N(f,h), k\rangle
  = \int_{\R^2} v[gf]\, h \cdot \Bigl(\nabla\bar k + \frac{\xi}{4}\bar k\Bigr)\,\frac{d\xi}{2\pi}.
\end{equation}
We use the symmetric part $\cN(f,h) = \frac12(N(f,h) + N(h,f))$. Symmetrization gives $\cN(f,h)$ vanishing first moments. For smooth compactly supported inputs, the test function $g$ in~\eqref{eq:weak-N} gives zero mass since $\nabla g + \frac{\xi}{4}g = 0$. Testing against $\xi_j g$ instead gives two double integrals which cancel upon interchanging the variables, by $K(z) = -K(-z)$. Local integrability of $|z|^{-1}$ justifies the interchange. Section~\ref{sec:nonlinear} extends the cancellation to energy solutions. It applies also to the linearized interaction, with $G$ as one input.

For $m \ne 0$ ($n = |m| \ge 1$), the radial Green kernel becomes a convolution if we replace $f_m(r)$ by
\[
  u(x) = r f_m(r), \qquad x = \log r,
\]
which is an isometry from $L^2(r\,dr)$ onto $L^2(\R, dx)$. In single-mode formulas $x$ will denote logarithmic radius. With the notation
\begin{equation}\label{eq:Bn-log}
  d(x) = r g(r), \qquad
  K_n(z) = \frac{e^{-n|z|}}{2n}, \qquad
  B_n u = \sigma u - d\, K_n * (d u),
\end{equation}
we claim that the last operator is precisely the rotation operator in~\eqref{eq:modal-eq}. The streamfunction $\psi$ solving $\Delta_m \psi = g f_m$ satisfies $(\partial_x^2 - n^2)\psi = d u$. The jump of $K_n'$ is $-1$, so the solution bounded at both ends for smooth compactly supported inputs is $\psi = -K_n * (du)$; neither of the homogeneous solutions $e^{\pm nx}$ is bounded at both ends. The planar logarithmic potential gives this solution: it is bounded near the origin by local integrability of the logarithm against a bounded density, and its nonradial part decays at infinity after subtraction of the circular mean. The radial velocity coefficient is $-im\psi/r$. Thus $g^{-1}v[g f_m]\cdot\nabla G = im g\psi/(8\pi)$, which gives~\eqref{eq:Bn-log} with the indicated minus sign.

Since $d$ is bounded, $K_n$ is even and $\|K_n\|_{L^1(\R)} = n^{-2}$, the operator $B_n$ is real, self-adjoint and uniformly bounded on $L^2(dx)$. In these coordinates the $V_m$ norm is uniformly equivalent to
\begin{equation}\label{eq:Vm-log}
  \|e^{-x} u'\|_{L^2(dx)} + \|(n e^{-x} + 1 + e^x)u\|_{L^2(dx)},
\end{equation}
because the radial derivative contribution in $V_m$ is $\|e^{-x}(u' - u)\|_{L^2}$ and $n \ge 1$.

\subsection{The oscillator and the energy space}\label{subsec:hilbert}

The part of the linearized operator that grows with the circulation is skew-adjoint. Thus the unweighted energy estimate depends only on the oscillator form on $V$ associated with $A$. We take derivatives in the distributional sense. To approximate in $V$ by smooth compactly supported functions we first truncate radially (cutoff derivative bounded by $C/R$ on $R \le r \le 2R$) and then mollify. The same argument works at both ends of the $x$-line in~\eqref{eq:Vm-log}. Subtracting the orthogonal components along $g, \xi_1 g, \xi_2 g \in V$ restores the moment conditions.

Angular Parseval decomposition holds on both $H$ and $V$ by Fej\'er averaging with the nonnegative trigonometric kernels $J_N(\theta) = N^{-1}|\sum_{j=0}^{N-1} e^{ij\theta}|^2$ and translation continuity of rotations. For the one-dimensional Fourier transform $\widehat h(\eta) = \int_\R e^{-i\eta x} h(x)\,dx$, Parseval's identity holds with measure $d\eta/(2\pi)$ (and similarly on $\R^2$ and for Hilbert-space-valued maps). Schur's test bounds any integral kernel dominated by $k(x-y)$ with $k \in L^1(\R)$ by $\|k\|_1$ on $L^2(\R)$, while any $L^2(dx\,dy)$ kernel is compact on $L^2$ by finite-rank approximation. Finally, bounded sequences in any of these separable Hilbert spaces possess weakly convergent subsequences, which compact operators map to strongly convergent subsequences.

\begin{lemma}[Oscillator form and unweighted linear evolution]\label{lem:energy}
On the moment-free subspace $V^\circ$, the quadratic form $q(f) = \langle Af, f\rangle$ satisfies
\begin{equation}\label{eq:coercivity}
  q(f) \ge \|f\|_H^2, \qquad \|f\|_V^2 \le 25\, q(f).
\end{equation}
For each fixed $m \in \Z$, $a \ge 1$, $0 < T < \infty$, $u(0) \in H_m$, and $F \in L^2(0,T; V_m^*)$, the linear evolution equation $(\partial_\tau + H_{\alpha,m})u = F$ admits a unique energy solution $u \in C([0,T]; H_m) \cap L^2(0,T; V_m)$ with $\partial_\tau u \in L^2(0,T; V_m^*)$. It satisfies the integrated form of the energy identity
\begin{equation}\label{eq:energy-id}
  \frac12 \frac{d}{d\tau}\|u\|_H^2 + q(u) = \Rea\langle F, u\rangle.
\end{equation}
Likewise, for every $\lambda \in \R$ and $F \in V_m^*$, the stationary equation $(H_{\alpha,m} - i\lambda)u = F$ has a unique solution $u \in V_m$.
\end{lemma}

\begin{proof}
The gap above the three excluded directions can be read off in Cartesian coordinates. The annihilation and creation operators $D_j = \partial_j + \xi_j/4$ ($j = 1, 2$) satisfy $A = \sum_{j=1}^2 D_j^* D_j$, $[D_j, D_k^*] = \frac12\delta_{jk}$ and $D_j g = 0$. Applying $(D_1^*)^j (D_2^*)^k$ to $g$ gives an orthogonal family of eigenfunctions of $A$ with eigenvalues $(j+k)/2$ and leading terms $(\xi_1/2)^j(\xi_2/2)^k g$. Their span is dense in $H$. Indeed, if $h \in H$ is orthogonal to all polynomial multiples of $g$, the Fourier transform of $hg$ vanishes: the exponential series can be integrated term by term, with majorant $|h|g e^{|\eta||\xi|} \in L^1$. Hence $hg = 0$.

The eigenspaces of total degree $0$ and $1$ are precisely $\operatorname{span}\{g, \xi_1 g, \xi_2 g\}$, which are removed in $H^\circ$. For the orthogonal projection $E$ onto the eigenfunctions of total degree at most $N$, integration by parts gives $q(f - Ef, Ef) = 0$, hence $q(f) \ge q(Ef)$; passing to $N \to \infty$ yields the first inequality in~\eqref{eq:coercivity}. The second follows from $\|\nabla f\|_H^2 + \frac{1}{16}\|rf\|_H^2 = q(f) + \frac12\|f\|_H^2$, so $\|f\|_V^2 \le 16(q(f) + \frac12\|f\|_H^2) + \|f\|_H^2 \le 25\,q(f)$. Since the values $q(Ef)$ are nondecreasing and bounded, orthogonality makes $Ef$ Cauchy in $V$. Because $A$ commutes with rotations, the same finite eigenprojections $E$ restrict to each angular mode $m$, are uniformly bounded on $V_m$ and by duality on $V_m^*$, and converge strongly on $V_m^*$ by the diagonal description $\sum |F_j|^2/\mu_j$ (with eigenvalues $\mu_j \ge 1$).

The only point to check before projecting the equation is invariance of the first-moment constraint. The explicit identity proved in Lemma~\ref{lem:first-mode} below puts the radial coefficient of the excluded direction $rg$ in $\ker B_1$ after the unitary change of variable. Thus $H_m$ reduces $H_{\alpha,m}$. On every finite Galerkin space the real part of the form of $H_{\alpha,m} - i\lambda$ is coercive by~\eqref{eq:coercivity}; the remaining part is $i$ times a self-adjoint matrix. This gives invertibility and $\|u\|_V \le 25\|F\|_{V^*}$. A weak limit solves $(H_{\alpha,m} - i\lambda)u = F$, and coercivity gives uniqueness.

For the evolution equation, solving the projected finite-dimensional ODE systems by matrix exponentials and applying Young's inequality produces a uniform bound on $\sup_{[0,T]}\|u\|_H^2 + \int_0^T\|u\|_V^2\,d\tau$ in terms of $\|u(0)\|_H^2 + \int_0^T\|F\|_{V^*}^2\,d\tau$. For fixed $m$ and $a$, the equation and uniform boundedness of the projections bound the time derivatives in $L^2(0,T; V_m^*)$. Weak limits in both Hilbert spaces satisfy the distributional equation and initial condition by integration by parts against smooth scalar test functions vanishing at $T$ times finite eigencombinations.

It remains to justify the time traces and the product rule used below. For $u \in L^2(0,T; V_m)$ with $u' \in L^2(0,T; V_m^*)$, the projections $Eu$ and their time derivatives converge in $L^2 V_m$ and $L^2 V_m^*$, respectively. Each coefficient has a continuous representative obtained by integrating its derivative. For a difference $z$ of two projections we integrate the derivative of $\|z\|^2$ from a time when the squared norm does not exceed its mean. This gives
\[
  \sup_{s \in [0,T]} \|z(s)\|_H^2
  \le T^{-1}\|z\|_{L^2 H}^2 + 2\|z'\|_{L^2 V^*} \|z\|_{L^2 V}.
\]
This yields continuity in $H_m$ and allows passage of the product rule to the limit, both for~\eqref{eq:energy-id} and for $\langle Qu, u\rangle$ whenever $Q$ is a bounded self-adjoint operator on $H_m$ mapping $V_m$ boundedly into itself. Polarization extends the product rule to mixed inner products,~\eqref{eq:energy-id} implies uniqueness, and the same argument holds on the direct sum of modes.
\end{proof}

\section{First harmonics and the inviscid eigenvalue problem}\label{sec:first-mode}

The rotation operator presents two distinct problems. On the first harmonics its kernel contains the translations; in higher modes we must exclude eigenfunctions under a weaker integrability condition than finite energy. Both questions involve the derivative of the angular velocity.

In Sections~\ref{sec:first-mode}--\ref{sec:proof-thm2} we use $x = \log r$ and denote differentiation in $x$ by a prime. We write
\[
  S(r) = -\sigma'(x) = -r\sigma_r(r), \qquad
  p(r) = 1 + r^{-4/3}, \qquad
  M(r) = \sqrt{p(r) S(r)}, \qquad
  z = \frac{r^2}{4}.
\]
Direct differentiation of $\sigma(r) = (1 - e^{-z})/z$ gives
\begin{equation}\label{eq:S-asymp}
  S(r) = \frac{2\bigl(1 - (1+z)e^{-z}\bigr)}{z}, \qquad
  1 - (1+z)e^{-z} = \int_0^z s e^{-s}\,ds, \qquad
  S(r) \asymp \min(r^2, r^{-2}).
\end{equation}
For $z \le 1$, the integral lies between $e^{-1}z^2/2$ and $z^2/2$, while for $z \ge 1$ it lies between $1 - 2e^{-1}$ and $1$. In particular, $S(r)/r^2 \to 1/4$ as $r \to 0$, $M(r) \asymp \min(r^{1/3}, r^{-1})$, and $|M'/M|$ is uniformly bounded on $\R$ (by differentiating the integral and using boundedness of $z^2 e^{-z}$ for $z \ge 1$). Consequently, $M(x)/M(y) \le C e^{|x-y|}$, and both $d/\sqrt{S}$ and $(1+r^2)d/\sqrt{S}$ are bounded on $\R$.

The infinitesimal translations in $m = \pm 1$ are spanned over the complex numbers by $r g(r) e^{\pm i\theta}$. Following Li, Wei, and Zhang~\cite{LWZ20}, we remove them by a triangular isometry on $H_{\pm 1}$ that conjugates $B_1$ to multiplication by $\sigma$. We give the construction because we need bounds for both the map and its adjoint in the weighted spaces.

\begin{lemma}[First-harmonic wave-operator isometry]\label{lem:first-mode}
On mode $n = 1$, there exists a unitary isometry $T$ from the moment-free subspace $\{u \in L^2(dx) : u \perp \phi\}$ onto $L^2(dx)$ (where $\phi(x) = r^2 g(r)$) satisfying $T B_1 = \sigma T$. Both $T$ and $T^*$ are bounded in the norm~\eqref{eq:Vm-log} and on $L^2(M^2 dx)$.
\end{lemma}

\begin{proof}
In logarithmic radius the first-moment condition on $f_{\pm 1}$ becomes $u \perp \phi$ in $L^2(dx)$, with $\phi(x) = r^2 g(r)$. The integral kernel of the isometry is determined by the cumulative mass
\[
  J(x) = \int_{-\infty}^x \phi(s)^2\,ds = 8\bigl(1 - (1+z)e^{-z}\bigr) = r^2 S(r).
\]
On the ambient space $L^2(dx)$ consider the following triangular operator and its adjoint:
\[
  T u(x) = u(x) - \frac{\phi(x)}{J(x)} \int_{-\infty}^x \phi(y) u(y)\,dy, \qquad
  T^* v(x) = v(x) - \phi(x) \int_x^\infty \frac{\phi(y) v(y)}{J(y)}\,dy.
\]
For $x > y$, the bounds $\phi(y) \le e^{2y}$, $J(x) \gtrsim \min(e^{4x}, 1)$, and the Gaussian decay of $\phi(x)$ as $x \to +\infty$ yield $|\phi(x)\phi(y)/J(x)| \le C e^{-2(x-y)}$. The same integrable majorant holds after multiplying by any fixed polynomial in $e^x$ on $\{x > y\}$, and likewise for first $x$-derivatives off the diagonal because $J'/J$ is bounded and $\phi'/\phi = 2 - r^2/4$. The boundary multiplier $\phi^2/J$ produced on differentiation is also bounded. Conjugating the kernel of $T$ and its transpose by $M$, $e^{-x}$, $1$, or $e^x$ therefore leaves $L^1$ convolution majorants in $x - y$, establishing boundedness of $T$ and $T^*$ on $L^2(dx)$, on $L^2(M^2 dx)$, and in~\eqref{eq:Vm-log}.

Setting $I(x) = \int_{-\infty}^x \phi u$, direct expansion gives $|Tu|^2 = |u|^2 - (|I|^2/J)'$. Since $|I(x)|^2/J(x) \le \int_{-\infty}^x |u|^2 \to 0$ as $x \to -\infty$, integrating over $\R$ and polarizing yields $T^* T = I_{\mathrm{op}} - \phi\langle\,\cdot\,, \phi\rangle/\|\phi\|^2$. If $T^* v = 0$, then $v = \phi F$ with $F(x) = \int_x^\infty \phi v / J$, which implies $(J F)' = 0$; since $F(+\infty) = 0$, we obtain $F \equiv 0$ and $v = 0$. Hence the isometric image of $\{u : u \perp \phi\}$ under $T$ is both closed and dense, so $T T^* = I_{\mathrm{op}}$.

Finally, for $x > y$, expanding the two triangular integrals in $T^* \sigma T$ and dividing the off-diagonal kernel by $\phi(x)\phi(y)$ gives
\[
  -\frac{\sigma(x)}{J(x)} + \int_x^\infty \frac{\sigma(s) J'(s)}{J(s)^2}\,ds
  = \int_x^\infty \frac{\sigma'(s)}{J(s)}\,ds
  = -\int_x^\infty e^{-2s}\,ds
  = -\frac12 e^{-2x},
\]
where we integrated by parts using $\sigma(+\infty) = 0$ and substituted $\sigma'/J = -S/(r^2 S) = -e^{-2s}$. Multiplying back by $\phi(x)\phi(y)$ yields $-\frac12 d(x) d(y) e^{y-x}$, and symmetry yields the region $x < y$. Adding the diagonal multiplication term $\sigma$ shows that $B_1 = T^* \sigma T$. In particular, $B_1 \phi = 0$ (as used in Lemma~\ref{lem:energy}) and $T B_1 = \sigma T$ on $\{u \perp \phi\}$.
\end{proof}

Throughout Sections~\ref{sec:commutator} and~\ref{sec:proof-thm2}, whenever $n = 1$, we apply the transformation of Lemma~\ref{lem:first-mode}, writing $B = \sigma$ and transporting the diffusion operator $A$ by $T$; for $n \ge 2$ we keep $B = B_n$. By Lemma~\ref{lem:first-mode}, the transported norms on $H$, $V$, $D$, and their duals are uniformly equivalent to the original ones, so~\eqref{eq:Vm-log} and~\eqref{eq:coercivity} remain valid up to absolute constants without requiring an explicit local formula for $T A T^*$. All velocity and nonlinear estimates in Section~\ref{sec:nonlinear} and all obstruction constructions in Sections~\ref{sec:linear-obstructions}--\ref{sec:quadratic-obstruction} are carried out in the original variables.

For higher harmonics we keep the nonlocal term. In Section~\ref{sec:commutator} the only weak limit available for removing the compact error will lie in $L^2(M^2 dx)$, not necessarily in $L^2(dx)$. This accounts for the hypothesis of the next lemma.

\begin{lemma}[Absence of weighted inviscid eigenfunctions]\label{lem:no-eigen}
Let $n \ge 2$ and $\lambda \in \R$. If $Mu \in L^2(dx)$ and $(B_n - \lambda)u = 0$ in distributions, then $u = 0$.
\end{lemma}

\begin{proof}
The convolution term gains two derivatives, even under the weighted hypothesis. Indeed, $d/M$ is bounded by~\eqref{eq:S-asymp}, so $Mu \in L^2$ implies $du \in L^2$. For $\psi = K_n * (du)$ we have $\psi, \psi', \psi'' \in L^2$ since $K_n, K_n' \in L^1$ and $-\psi'' + n^2\psi = du$. In particular, $\psi$ and $\psi'$ are continuous. The equation $(\sigma - \lambda)u = d\psi$ now implies by Cauchy--Schwarz applied to $du$ and $\psi$ that $\int_\R |\sigma - \lambda|\,|u|^2\,dx < \infty$. Integration by parts with cutoffs tending to $1$ yields
\[
  \int_\R (\sigma - \lambda)|u|^2\,dx
  = \int_\R \psi\,\overline{du}\,dx
  = \int_\R \bigl(|\psi'|^2 + n^2|\psi|^2\bigr)\,dx \ge 0.
\]
If $\lambda \ge 1$, then $\sigma(x) - \lambda < 0$ for every finite $x$, forcing $u = 0$.

For $\lambda \le 0$, we establish the comparison inequality
\begin{equation}\label{eq:Kn-compare}
  0 \le \langle K_n * (du), du\rangle \le \frac1n \int_\R \sigma |u|^2\,dx.
\end{equation}
Indeed, $K_n \le n^{-1} K_1$ pointwise, and $d K_1 * (d\phi) = \sigma\phi$ by Lemma~\ref{lem:first-mode}. Inside the nonnegative double integral $\iint K_1(x-y) d(x)|u(x)|\,d(y)|u(y)|\,dx\,dy$, applying $2|u(x)u(y)| \le |u(x)|^2 \phi(y)/\phi(x) + |u(y)|^2 \phi(x)/\phi(y)$ yields~\eqref{eq:Kn-compare} directly. Since $\sigma - \lambda \ge \sigma > 0$ and $n \ge 2$, combining the energy identity with~\eqref{eq:Kn-compare} forces $u = 0$.

The remaining case $0 < \lambda < 1$ has a critical radius. By~\eqref{eq:S-asymp} and the limits $\sigma(-\infty) = 1$ and $\sigma(+\infty) = 0$, there is exactly one $x_0 \in \R$ with $\sigma(x_0) = \lambda$. The zero is simple since $\sigma'(x_0) = -S(e^{x_0}) < 0$. As $u \in L^2_{\mathrm{loc}}$ and $d(x_0) > 0$, the identity $u = d\psi/(\sigma - \lambda)$ forces $\psi(x_0) = 0$. We can therefore integrate by parts on $(x_0, \infty)$ without a boundary contribution at $x_0$. Since $\sigma - \lambda \le 0$ on $(x_0, \infty)$, we find
\[
  \int_{x_0}^\infty \bigl(|\psi'|^2 + n^2|\psi|^2\bigr)\,dx
  = \int_{x_0}^\infty (\sigma - \lambda)|u|^2\,dx \le 0.
\]
Hence $\psi \equiv 0$ on $[x_0, \infty)$, and by continuity $\psi(x_0) = \psi'(x_0) = 0$. To the left of $x_0$, $\psi$ satisfies the linear ODE $\psi'' = (n^2 - d^2/(\sigma - \lambda))\psi$, whose coefficient is bounded by $C/(x_0 - x)$ on a short interval $[x_0 - \delta, x_0]$. On this interval, $|\psi(x)| \le (x_0 - x)\sup_{[x_0-\delta, x_0]} |\psi'|$, so integrating $\psi''$ from $x$ to $x_0$ gives $\sup_{[x_0-\delta, x_0]} |\psi'| \le C\delta \sup_{[x_0-\delta, x_0]} |\psi'|$. Choosing $C\delta < 1$ forces $\psi \equiv 0$ on $[x_0 - \delta, x_0]$. Covering any remaining compact subinterval of $(-\infty, x_0 - \delta]$ by finitely many short intervals with bounded coefficient yields $\psi \equiv 0$ on $\R$, and therefore $u = 0$ almost everywhere.
\end{proof}

\section{A bounded log-radial commutator retaining local shear}\label{sec:commutator}

Formally, differentiating the angular velocity along a suitable radial vector field produces exactly the local shear weight. The derivative itself is not a bounded test operator for the diffusion form. We use a finite displacement instead: the commutator of the resulting skew-adjoint multiplier $P = P_b$ with $B$ recovers $b^{2/3}\|Mu\|^2$ up to the energy and a compact error in finitely many modes. All inner products and $L^2$ norms here use $dx$.

\begin{lemma}[Bounded log-radial unitary commutator]\label{lem:commutator}
For every $b \ge 1$ and $n \ge 1$, there exists a real skew-adjoint bounded operator $P = P_b$ satisfying $\|P\|_{H\to H} + \|P\|_{V\to V} \le C$ and
\begin{equation}\label{eq:comm-lower}
  -b\langle [P, B]u, u\rangle
  \ge c_0 b^{2/3}\|Mu\|^2 - C_0\|u\|_V^2 - C_0 b^{2/3}\|\cK_n Mu\|^2,
\end{equation}
where $c_0, C_0, C > 0$ are absolute constants, $[P, B] = PB - BP$, and $\{\cK_n\}_{n \ge 1}$ is a family of compact operators on $L^2(dx)$ independent of $b$ such that $\cK_n = 0$ except for finitely many $n \ge 2$. The left-hand side of~\eqref{eq:comm-lower} is real.
\end{lemma}

\begin{proof}
We first compute the form suggested by the vector field. At the left end of the logarithmic line its kernel does not decay along the diagonal, so compactness alone cannot give the estimate. We separate the limiting convolution before replacing the derivative by a finite displacement.

\medskip
\noindent\emph{The differential commutator.}
For a real weight $k(x)$, let $D_k = k\partial_x + \frac12 k'$, which is skew-symmetric on $C_c^\infty(\R)$. Evaluating the form commutator with $k = p(r) = 1 + r^{-4/3}$ on smooth compact tests, the multiplication part gives $-[D_p, \sigma] = pS = M^2$. For $n = 1$, $B = \sigma$ and we set $R_1 = 0$. For $n \ge 2$, integrating by parts in the second variable of $C_n = d K_n * d$ yields a symmetric off-diagonal form whose kernel, after dividing on both sides by $M$, is
\begin{equation}\label{eq:Rn-kernel}
  \begin{split}
    R_n(x, y) &= \frac{d(x) d(y) K_n(x-y)}{M(x) M(y)}
      \Bigl[p(x) L_d(x) + p(y) L_d(y) \\
    &\qquad + \tfrac12\bigl(p'(x) + p'(y)\bigr)
      - n\sgn(x-y)\bigl(p(x) - p(y)\bigr)\Bigr],
  \end{split}
\end{equation}
where the logarithmic derivative is $L_d(x) = d'(x)/d(x) = 1 - r^2/4$. Since $K_n$ is continuous and differentiated only once, there is no diagonal mass. The two terms involving derivatives of the weight have the same sign because of the integration by parts in $y$. Using~\eqref{eq:S-asymp} together with $|p'| \le \frac43 p$ and $(p(x)/p(y))^{1/2} \le e^{2|x-y|/3}$, we find
\begin{equation}\label{eq:Rn-bound}
  |R_n(x, y)| \le C \frac{1+n}{n} e^{-(n - 2/3)|x-y|}.
\end{equation}
Schur's test therefore gives $\|R_n\|_{L^2\to L^2} \le C'/n$ for $n \ge 2$, so there exists a fixed integer $N \ge 2$ such that $I + R_n \ge \frac12 I$ for all $n \ge N$.

\medskip
\noindent\emph{The convolution at the core.}
Fix $2 \le n < N$. As $x, y \to -\infty$ with $z = x - y$ held fixed, we have $d/\sqrt{S} \to 2$, $p'/p \to -4/3$, and $L_d \to 1$, so~\eqref{eq:Rn-kernel} converges to the translation-invariant convolution kernel
\begin{equation}\label{eq:Rn-minus}
  R_n^-(z) = \frac{2}{n}\Bigl[\bigl(n + \tfrac13\bigr)e^{-(n - 2/3)|z|}
  - \bigl(n - \tfrac13\bigr)e^{-(n + 2/3)|z|}\Bigr],
\end{equation}
whereas at the other end, $x, y \to +\infty$ with $x - y$ fixed, the kernel tends exponentially to zero. We therefore set $\cK_n = R_n - \1_{x < 0}\, R_n^- * \1_{x < 0}$ for $2 \le n < N$, and $\cK_n = 0$ otherwise.

To prove compactness of $\cK_n$ on $L^2(dx)$, fix $J_0 > 0$. The part with $|x-y| > J_0$ has operator norm exponentially small in $J_0$ by~\eqref{eq:Rn-bound}. On the strip $|x-y| \le J_0$, the scalar limits above are uniform outside $[-L_0, L_0]^2$, so discarding the complement of that square gives operator norm at most $2J_0$ times a supremum tending to zero as $L_0 \to \infty$, while the bounded kernel supported on $[-L_0, L_0]^2$ is Hilbert--Schmidt and hence compact.

Evaluating the Fourier multiplier of~\eqref{eq:Rn-minus} directly gives
\[
  \widehat{R}_n^-(\eta)
  = \frac{4}{n}\left[
    \frac{(n + 1/3)(n - 2/3)}{(n - 2/3)^2 + \eta^2}
    - \frac{(n - 1/3)(n + 2/3)}{(n + 2/3)^2 + \eta^2}
  \right].
\]
For every $n \ge 2$, we have $(n - 2/3)/(n + 2/3) \ge 1/2$ and $(n - 2/3)^2 + \eta^2 < (n + 2/3)^2 + \eta^2$, so the first fraction is at least half the second. Consequently,
\[
  \widehat{R}_n^-(\eta)
  \ge -\frac{2(n - 1/3)}{n(n + 2/3)}
  \ge -\frac{2}{3}
\]
(evaluating at $n = 2$ gives $-5/8 > -2/3$, and $2/n \le 2/3$ for $n \ge 3$). Applying Parseval's identity to the zero extension of $\1_{x<0} v$ yields, for every $n \ge 1$ and $v \in L^2(dx)$,
\begin{equation}\label{eq:Rn-coercive}
  \langle (I + R_n)v, v\rangle \ge \frac13\|v\|^2 - \|\cK_n v\|\,\|v\|.
\end{equation}

\medskip
\noindent\emph{From the vector field to a bounded multiplier.}
The vector field grows towards the core. There angular diffusion already controls the desired weight, so we can stop the flow. Let $\ell = b^{-1/4}$ and fix a smooth cutoff $0 \le \chi \le 1$ equal to $0$ on $[0, 1]$ and $1$ on $[2, \infty)$. One such cutoff is the normalized integral of $\exp(-1/((s-1)(2-s)))$ on $(1,2)$. We put
\[
  p_b(x) = p(e^x)\chi(e^x/\ell), \qquad h(x) = b^{-1/3} p_b(x).
\]
Because $b^{-1/3}\ell^{-4/3} = 1$ and the first two $x$-derivatives of $p_b$ are bounded by $Cp$ and vanish for $r \le \ell$, the functions $h, h', h''$ are uniformly bounded independently of $b \ge 1$. Moreover, the normalized form of $-[D_{p_b}, B]$ divided on both sides by $M$ defines a bounded operator $L_b$ on $L^2(dx)$, since its multiplication part is $\chi(r/\ell)$ and its nonlocal kernel satisfies~\eqref{eq:Rn-bound} uniformly in $b$. The difference $L_b - (I + R_n)$ has kernel (including its diagonal part) supported where at least one of the two radii does not exceed $2\ell$. Splitting the bilinear form into rows with small radius and remaining columns with small radius, and using $r M(r) \lesssim r^{4/3}$ for $r \le 2\ell$, we obtain
\begin{equation}\label{eq:cutoff-err}
  \bigl|\langle (L_b - I - R_n)Mu, Mu\rangle\bigr|
  \le C \|\1_{r \le 2\ell} Mu\|\,\|Mu\|
  \le C \ell^{4/3} \|r^{-1} u\|\,\|Mu\|
  \le C b^{-1/3}\|u\|_V\|Mu\|.
\end{equation}
In addition, since $M p \lesssim r^{-1}$ at both ends by~\eqref{eq:S-asymp}, we have
\[
  b^{1/3} M(|h| + |h'|) \lesssim r^{-1}.
\]

Let $X_t(x)$ solve the flow ODE $dX_t/dt = h(X_t)$ with $X_0(x) = x$, and define the unitary group $U_t u(x) = (X_t'(x))^{1/2} u(X_t(x))$, where the prime here denotes differentiation with respect to the initial point $x$. Picard iteration on intervals shorter than $(2 + 2\|h'\|_\infty)^{-1}$ gives a unique flow for all times since the vector field is bounded. Differentiating in the initial point gives $X_t' = \exp(\int_0^t h'(X_s)\,ds)$ and $X_t'' = X_t'\int_0^t h''(X_s)X_s'\,ds$. For $|t| \le 1$, the displacement $|X_t(x) - x|$ and $|X_t''|$ are uniformly bounded, $X_t'$ is bounded above and below by positive absolute constants, and $U_t^* = U_{-t}$. By change of variables, $U_t$ is uniformly bounded on $H$, on $V$ (via~\eqref{eq:Vm-log}), and on $L^2(M^2 dx)$ for $|t| \le 1$.

On smooth tests, the group property gives $\partial_t U_t u = U_t D_h u = D_h U_t u$. Integrating over $[0, t]$ and invoking the bound on $M(|h| + |h'|)$ together with~\eqref{eq:Vm-log} yields
\begin{equation}\label{eq:Ut-diff}
  b^{1/3}\|M(U_t - I)u\| \le C b^{1/3}\|M D_h u\| \le C\|u\|_V
  \qquad (|t| \le 1).
\end{equation}
With $P = (U_1 - U_{-1})/2$, unitarity gives a bounded real skew-adjoint operator. To compute its commutator, we differentiate $s \mapsto U_s B U_{t-s}$ on smooth tests. This is legitimate since $B$ maps smooth tests into $H^1(\R)$ by~\eqref{eq:Bn-log} and~\eqref{eq:S-asymp}; equivalently one can move $U_s$ to the test side. We obtain
\[
  [U_t, B] = \int_0^t U_s [D_h, B] U_{t-s}\,ds
  = -b^{-1/3} \int_0^t U_s M L_b M U_{t-s}\,ds.
\]
The forms extend to $V$ by boundedness. For $t = \pm 1$ we compare the integrand in the quadratic form, $\langle L_b(M U_{t-s} u),\, M U_{-s} u\rangle$, with its value when both $M U_{t-s} u$ and $M U_{-s} u$ are replaced by $M u$. Replacing one factor at a time costs at most $C b^{-1/3}\|u\|_V\|Mu\|$, by~\eqref{eq:Ut-diff} and uniform weighted boundedness of $U_{\pm s}$. Because the signed average $\frac12(\int_0^1 - \int_0^{-1})$ carries total weight $1$, multiplying by $b$ yields
\[
  -b\langle [P, B]u, u\rangle
  \ge b^{2/3}\langle L_b Mu, Mu\rangle - C b^{1/3}\|u\|_V\|Mu\|.
\]
Combining this with~\eqref{eq:Rn-coercive},~\eqref{eq:cutoff-err}, and Young's inequality (absorbing less than $1/3$ of $b^{2/3}\|Mu\|^2$ in total) establishes~\eqref{eq:comm-lower}.
\end{proof}

\subsection{Uniform elimination of the compact remainder}\label{subsec:compact}

The error $b^{2/3}\|\cK_n Mu\|^2$ need not be small on an arbitrary function. For an approximate inviscid eigenfunction it is small by compactness of $\cK_n$ and Lemma~\ref{lem:no-eigen}. The dependence on the spectral parameter in the next estimate will also allow us to keep both time traces.

\begin{lemma}[Uniform control of the compact remainder]\label{lem:compact}
For every $\delta > 0$, there exists $C_\delta < \infty$ independent of $n \ge 1$ and $\lambda \in \R$ such that
\begin{equation}\label{eq:compact-est}
  \|\cK_n M u\| \le \delta \|Mu\| + \frac{C_\delta}{1 + |\lambda|}\|(B - \lambda)u\|_{V^*},
  \qquad u \in V, \quad \lambda \in \R.
\end{equation}
\end{lemma}

\begin{proof}
We have $\cK_n = 0$ except in the finite range $2 \le n < N$. We may therefore fix $n$ and take the maximum of the resulting constants $C_\delta$ at the end. If~\eqref{eq:compact-est} fails for some $\delta > 0$, there are sequences $u_j \in V$ and $\lambda_j \in \R$ normalized by $\|Mu_j\| = 1$ such that $\|\cK_n Mu_j\| > \delta$ while $(1 + |\lambda_j|)^{-1}\|(B - \lambda_j)u_j\|_{V^*} \to 0$.

On a subsequence we have $Mu_j \rightharpoonup v$ weakly in $L^2(dx)$ and $\lambda_j \to \lambda \in \R \cup \{\pm\infty\}$. Writing $u = v/M$, we have $u_j \to u$ distributionally on $C_c^\infty(\R)$, and since $d/M \in L^\infty(\R)$, $du_j \rightharpoonup du$ weakly in $L^2(dx)$, so the nonlocal term $d K_n * (du_j)$ passes to the distributional limit $d K_n * (du)$.

For a finite limit $\lambda \in \R$ we obtain $(B_n - \lambda)u = 0$ distributionally with $Mu = v \in L^2$, forcing $v = 0$ by Lemma~\ref{lem:no-eigen}. If $\lambda = \pm\infty$, dividing $(B_n - \lambda_j)u_j$ by $1 + |\lambda_j|$ directly yields $u = 0$ and hence $v = 0$. In either case, compactness of $\cK_n$ implies $\|\cK_n Mu_j\| \to \|\cK_n v\| = 0$, contradicting $\|\cK_n Mu_j\| > \delta$.
\end{proof}

\begin{lemma}[Spacetime estimate with endpoint terms]\label{lem:spacetime-endpoint}
Let $s = \pm 1$, $b \ge 1$, $n \ge 1$, and $u \in C([0,T]; H) \cap L^2(0,T; V)$ with $\partial_\tau u \in L^2(0,T; V^*)$. Putting $E = \partial_\tau u + i s b B u$, we have
\begin{equation}\label{eq:spacetime-E}
  b^{2/3}\int_0^T \|Mu\|^2\,d\tau
  \le C\biggl(\|u(0)\|^2 + \|u(T)\|^2
  + \int_0^T \bigl(\|u\|_V^2 + \|E\|_{V^*}^2\bigr)\,d\tau\biggr),
\end{equation}
with an absolute constant $C > 0$.
\end{lemma}

\begin{proof}
We choose the sign of the multiplier to cancel the sign of the transport term. With $Q = i s P$, Lemma~\ref{lem:commutator} gives a bounded self-adjoint operator on $H$ mapping $V$ boundedly into $V$. The product rule of Lemma~\ref{lem:energy}, transported by $T$ for $n = 1$, gives
\[
  \frac{d}{d\tau}\langle Q u, u\rangle
  = b\langle [P, B]u, u\rangle + 2\Rea\langle E, Q u\rangle.
\]
Integrating over $[0, T]$ and invoking~\eqref{eq:comm-lower} together with $\|Q\|_{H\to H} + \|Q\|_{V\to V} \le C$ gives~\eqref{eq:spacetime-E} with an additional error term $C_1 b^{2/3}\int_0^T \|\cK_n Mu\|^2\,d\tau$ on the right-hand side.

It remains to estimate the compact term. We extend $u$ and $E$ by zero outside $[0, T]$. The extension need not be continuous, so its time derivative contributes two boundary terms. Integration by parts against vectors in $V$ gives the Fourier identity
\[
  i s b \Bigl(B + \frac{\eta}{s b}\Bigr)\widehat u(\eta)
  = \widehat E(\eta) + u(0) - e^{-i\eta T} u(T).
\]
Applying Lemma~\ref{lem:compact} with $\lambda = -\eta/(sb)$, squaring via $(x + y)^2 \le 2(x^2 + y^2)$, and using Parseval's identity in time alongside $\|H \hookrightarrow V^*\| \lesssim 1$, we obtain
\begin{equation}\label{eq:compact-time}
  \begin{split}
    b^{2/3}\int_0^T \|\cK_n Mu\|^2\,d\tau
    &\le 2\delta^2 b^{2/3}\int_0^T \|Mu\|^2\,d\tau \\
    &\quad + C_\delta' \biggl(b^{-4/3}\int_0^T \|E\|_{V^*}^2\,d\tau
      + b^{-1/3}\bigl(\|u(0)\|^2 + \|u(T)\|^2\bigr)\biggr),
  \end{split}
\end{equation}
where the endpoint prefactor uses $\int_\R (1 + |\eta|/b)^{-2}\,d\eta = 2b$, giving $b^{2/3} b^{-2} \cdot 2b = 2b^{-1/3}$. Choosing $\delta > 0$ so that $2 C_1 \delta^2 \le 1/2$ and using $b \ge 1$ absorbs the first term and yields~\eqref{eq:spacetime-E}.
\end{proof}

\section{Resolvent bounds and exponential decay}\label{sec:proof-thm2}

For the resolvent estimate we need~\eqref{eq:spacetime-Dm} with $D_m^*$ in place of $V_m^*$ on the right. The distinction is quantitative: since $M$ is bounded on $\R$, the spaces $D_m^*$ and $V_m^*$ coincide for fixed $b$. We must avoid losing the norm comparison factor in the forcing term.

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
For $m = 0$ we have $\Lambda_0 = 0$ and $D_0 = V_0$, so~\eqref{eq:coercivity} and~\eqref{eq:energy-id} give~\eqref{eq:spacetime-Dm}. We may now fix $m \ne 0$ ($n = |m| \ge 1$, $s = \sgn(m)$, $b = a n \ge 1$) and write $D = D_m$. When $n = 1$ we work in the coordinates of Lemma~\ref{lem:first-mode}; the equivalence constants are uniform.

From the boundedness of $M$ and Lemma~\ref{lem:commutator} (via~\eqref{eq:Ut-diff} and uniform weighted boundedness of $U_{\pm 1}$), we have the operator bounds
\begin{equation}\label{eq:D-dual-bounds}
  \|v\|_D \lesssim b^{1/3}\|v\|_V, \qquad
  \|F\|_{V^*} \lesssim b^{1/3}\|F\|_{D^*}, \qquad
  \|Qv\|_D \lesssim \|v\|_D.
\end{equation}
Let $u$ be the energy solution of $\partial_\tau u + A u + i s b B u = F$ on $[0, T]$, and put
\[
  Z = \biggl(\int_0^T \|u(\tau)\|_D^2\,d\tau\biggr)^{1/2}, \qquad
  Y = \|F\|_{L^2(0,T; D^*)}, \qquad
  I_0 = \|u(0)\|_H^2.
\]
All quantities are finite on $[0, T]$ by Lemma~\ref{lem:energy}. Testing the equation with $u$ via~\eqref{eq:coercivity} and~\eqref{eq:energy-id} gives
\begin{equation}\label{eq:base-energy}
  \sup_{0 \le s \le T}\|u(s)\|_H^2 + \int_0^T \|u\|_V^2\,d\tau \le C(I_0 + Y Z).
\end{equation}
We return to the proof of Lemma~\ref{lem:spacetime-endpoint} rather than apply its conclusion to $E = F - A u$. In the multiplier identity the last bound in~\eqref{eq:D-dual-bounds} lets us pair the forcing directly with the test function in the dissipation norm. The diffusion form is bounded on $V$, so
\[
  \biggl|\int_0^T \langle E, Q u\rangle\,d\tau\biggr|
  \le C\biggl(Y Z + \int_0^T \|u\|_V^2\,d\tau\biggr).
\]
The only remaining squared dual norm occurs in~\eqref{eq:compact-time}, where the second inequality of~\eqref{eq:D-dual-bounds} costs less than the prefactor gained by the time transform:
\[
  b^{-4/3}\int_0^T \|E\|_{V^*}^2\,d\tau
  \lesssim b^{-4/3} b^{2/3} Y^2 + b^{-4/3}\int_0^T \|u\|_V^2\,d\tau
  \lesssim Y^2 + \int_0^T \|u\|_V^2\,d\tau.
\]
Combining this absorption with~\eqref{eq:base-energy} yields $Z^2 \le C(I_0 + Y Z + Y^2)$. Absorbing half of $Z^2$ by Young's inequality produces the unshifted spacetime estimate
\begin{equation}\label{eq:unshifted-spacetime}
  \sup_{0 \le s \le T}\|u(s)\|_H + Z \le C_1\bigl(\|u(0)\|_H + Y\bigr).
\end{equation}

The constant in~\eqref{eq:unshifted-spacetime} is independent of the length of the time interval. For~\eqref{eq:resolvent-Dm}, let $v \in V_m$ be the unique solution of $(H_{\alpha,m} - i\lambda)v = F$ from Lemma~\ref{lem:energy}, and set $u(\tau) = e^{-i\lambda\tau} v$. Then $u$ solves $(\partial_\tau + H_{\alpha,m})u = e^{-i\lambda\tau} F$. We divide~\eqref{eq:unshifted-spacetime} by $\sqrt{T}$ and let $T \to \infty$. The initial value term disappears, leaving $\|v\|_{D_m} \le C_1 \|F\|_{D_m^*}$.

It remains to see how much exponential weight $e^{c\Lambda_m\tau}$ the estimate permits. For this we use the pointwise lower bounds on
\[
  d_b(r)^2 = r^{-2} + 1 + r^2 + b^{2/3} M(r)^2.
\]
By~\eqref{eq:Vm-log} and~\eqref{eq:Dm-norm}, $\|d_b u\|_H \lesssim \|u\|_D$. Moreover,~\eqref{eq:S-asymp} gives the two-regime lower bound
\begin{equation}\label{eq:db-lower}
  d_b(r) \gtrsim
  \begin{cases}
    b^{1/4}, & r \le 1, \\
    r + b^{1/3}/r, & r \ge 1,
  \end{cases}
\end{equation}
using $r^{-1}$ for $r \le b^{-1/4}$ and $b^{1/3} r^{1/3}$ for $b^{-1/4} \le r \le 1$. Since $r^2 + n^2/r^2 \ge 2n$ and $r^2 + b^{2/3}/r^2 \ge 2b^{1/3}$, it follows that
\begin{equation}\label{eq:Lambda-dom}
  \Lambda_m \|u\|_H^2 \le C_2 \|u\|_D^2.
\end{equation}
Applying~\eqref{eq:Lambda-dom} to each factor of the pivot pairing gives $\|\Lambda_m u\|_{D^*} \le C_2 \|u\|_D$. The equation for $e^{c\Lambda_m\tau} u$ has the additional forcing $c\Lambda_m e^{c\Lambda_m\tau} u$. In~\eqref{eq:unshifted-spacetime} we can therefore absorb this term by choosing $0 < c \le (2 C_1 C_2)^{-1}$. Returning to the original variables and using $\|F\|_{D_m^*} \le \|F\|_{V_m^*}$ yields~\eqref{eq:spacetime-Dm}.
\end{proof}

As an immediate consequence of~\eqref{eq:resolvent-Dm} and~\eqref{eq:Lambda-dom}, the unweighted resolvent obeys the global bound
\begin{equation}\label{eq:global-resolvent-upper}
  \sup_{\lambda \in \R} \|(H_{\alpha,m} - i\lambda)^{-1}\|_{H_m \to H_m}
  \lesssim \Lambda_m^{-1}.
\end{equation}
The matching lower bound is proved in Theorem~\ref{thm:all-radii}.

\section{Nonlinear closure in Gaussian \texorpdfstring{$L^2$}{L2}}\label{sec:nonlinear}

The slowest decay in Theorem~\ref{thm:linear} occurs where the Gaussian has already made the vorticity small. In estimating velocity we can therefore use the stronger core bound $d_b(r) \gtrsim b^{1/4}$ from~\eqref{eq:db-lower}. The resulting factor $a^{-1/4}$ on the nonradial modes gives the threshold $\|\omega_0\|_X \le c_*\nu^{3/4}$. For uniqueness we shall dispense with the enhanced weights altogether.

\subsection{Velocity bounds for individual modes}\label{subsec:velocity}

The velocity and the advected vorticity play different roles. The velocity induced by a radial vorticity is purely tangential and decays at infinity. We then place the spatial weight on the vorticity instead.

\begin{lemma}[Gaussian velocity and weighted vorticity bounds]\label{lem:velocity}
In the original untransformed variables, let $v_m$ denote the pair of polar velocity components of $v[g P_m f]$ with the factor $e^{im\theta}$ omitted. For every $a \ge 1$,
\begin{equation}\label{eq:vel-bounds}
  \begin{split}
    |v_0(r)| &\lesssim (1 + r)^{-1} \|f_0\|_H, \\
    \|v_m\|_\infty &\lesssim a^{-1/4} |m|^{-3/4} \|f_m\|_{D_m} \qquad (m \ne 0), \\
    \|(1 + r)^{-1} f_m\|_H &\lesssim (a|m|)^{-1/4} \|f_m\|_{D_m} \qquad (m \ne 0).
  \end{split}
\end{equation}
Furthermore, for $|m| \ge 2$ we have the unweighted bound $\|v_m\|_\infty \lesssim |m|^{-1/2}\|f_m\|_H$.
\end{lemma}

\begin{proof}
For $m = 0$ the velocity is given by $v_\theta[gf_0](r) = r^{-1}\int_0^r s g(s) f_0(s)\,ds$. Cauchy--Schwarz yields $|v_0(r)| \le r^{-1}(\int_0^r s g(s)^2\,ds)^{1/2}\|f_0\|_H \lesssim (1+r)^{-1}\|f_0\|_H$. To pair this bound with a nonradial input we use the third estimate in~\eqref{eq:vel-bounds}. Indeed,~\eqref{eq:db-lower} gives $d_b(r) \gtrsim b^{1/4}$ on $r \le 1$ and $(1+r)d_b(r) \gtrsim r^2 + b^{1/3} \ge b^{1/4}$ on $r \ge 1$.

For $m \ne 0$ ($n = |m|$) we return to $x = \log r$ and $u(x) = r f_m(r)$ as in~\eqref{eq:Bn-log}. Since $|K_n'(z)| = n K_n(z)$ for $z \ne 0$, both polar components of $v_m$ satisfy
\begin{equation}\label{eq:vm-int}
  |v_m(e^x)| \le C \int_\R e^{-n|x-y| + y - x} g(e^y) |u(y)|\,dy.
\end{equation}
When $n \ge 2$, the exponential factor is bounded by $e^{-(n-1)|x-y|}$, whose $L^2(dy)$ norm equals $(n-1)^{-1/2} \asymp n^{-1/2}$. Using $g \le 1$ gives the unweighted bound $\|v_m\|_\infty \lesssim n^{-1/2}\|f_m\|_H$, while combining with $\sup_r g(r)/d_b(r) \lesssim b^{-1/4}$ (from~\eqref{eq:db-lower} and boundedness of $rg(r)$) yields $\|v_m\|_\infty \lesssim n^{-1/2} b^{-1/4}\|f_m\|_{D_m} = a^{-1/4} n^{-3/4}\|f_m\|_{D_m}$.

For $n = 1$ this argument breaks down: the exponential in~\eqref{eq:vm-int} is bounded by $1$ but does not decay for $y > x$. We retain the full weight $d_b(e^y)$ inside Cauchy--Schwarz. This gives $\|v_{\pm 1}\|_\infty \lesssim I_b^{1/2}\|f_{\pm 1}\|_{D_{\pm 1}}$, where, with $\ell = b^{-1/4}$,
\[
  I_b = \int_\R \frac{g(e^y)^2}{d_b(e^y)^2}\,dy
  \lesssim \int_0^\ell r^2\,\frac{dr}{r}
  + b^{-2/3}\int_\ell^1 r^{-2/3}\,\frac{dr}{r}
  + b^{-2/3}\int_1^\infty r^2 e^{-r^2/4}\,\frac{dr}{r}
  \lesssim b^{-1/2}.
\]
The three contributions are, respectively, $\ell^2/2 = \frac12 b^{-1/2}$, $\frac32 b^{-2/3}(\ell^{-2/3} - 1) \le \frac32 b^{-1/2}$ and $O(b^{-2/3})$. In particular the middle integral is governed by its lower endpoint, not by a logarithm of the ratio of the endpoints. Thus $I_b^{1/2} \lesssim b^{-1/4} = a^{-1/4}$.
\end{proof}

In the uniqueness argument a competing solution need not satisfy the weighted spacetime bound. We use instead the following estimate for every $f \in V$ and $R \ge 1$:
\begin{equation}\label{eq:vel-interp}
  \|v[gf]\|_\infty \lesssim R\|f\|_H + R^{-1/2}\|f\|_V.
\end{equation}
The part of the Biot--Savart integral with $|z| > R^{-1}$ is bounded by $C R\|gf\|_{L^1} \lesssim R\|f\|_H$. On $|z| \le R^{-1}$ we have $\||z|^{-1}\|_{L^{4/3}(|z|\le R^{-1})} = C R^{-1/2}$, so we apply H\"older's inequality and Ladyzhenskaya's inequality $\|k\|_{L^4}^4 \le 4\|k\|_{L^2}^2\|\partial_1 k\|_{L^2}\|\partial_2 k\|_{L^2}$ to $k = gf$. The estimate~\eqref{eq:vel-interp} holds also on the full space without moment normalization and extends~\eqref{eq:weak-N}, the moment cancellations, and the modal velocity formulas to all $f \in V$. In particular, for radial $f, h$ we have $N(f, h) = 0$ because $v[gf]$ is purely tangential and $gh$ is radial.

\subsection{Summation over the angular modes}\label{subsec:bilinear}

The frequency factor in the velocity estimate is square summable in the nonzero angular frequencies. To use it in a product we take the time supremum of the other factor before summing over its modes. This determines the order of the norms below.

For $0 < T \le \infty$, set $\rho_m(\tau) = e^{c\Lambda_m\tau}$ with the constant $c > 0$ of Theorem~\ref{thm:linear}, and define the solution and forcing norms
\begin{equation}\label{eq:ET-FT}
  \begin{split}
    \|f\|_{\cE_T}^2 &= \sum_{m \in \Z} \biggl(\sup_{0 \le \tau \le T}\|\rho_m(\tau) f_m(\tau)\|_H^2
      + \int_0^T \|\rho_m(\tau) f_m(\tau)\|_{D_m}^2\,d\tau\biggr), \\
    \|F\|_{\cF_T}^2 &= \sum_{m \in \Z} \int_0^T \|\rho_m(\tau) F_m(\tau)\|_{V_m^*}^2\,d\tau,
  \end{split}
\end{equation}
where for $T = \infty$ the supremum runs over all finite $\tau \ge 0$ and modal representatives are required to belong to $C([0,T]; H_m)$ (or $C([0,\infty); H_m)$). To see that $\cE_T$ is complete, we first take componentwise limits. They are continuous by weighted uniform convergence and agree with the $L^2$ limits on finite intervals. Passing to the limit in each finite partial sum gives the full bound. The tail of the squared suprema controls uniform convergence of the unweighted $H$-valued series.

We denote by $\cS f^{\mathrm{in}}$ the homogeneous linear evolution and by $\cR F$ the zero-initial-data forced linear evolution. Uniqueness on overlapping intervals and Theorem~\ref{thm:linear} furnish an absolute constant $C_L \ge 1$ such that
\begin{equation}\label{eq:linear-SR}
  \|\cS f^{\mathrm{in}}\|_{\cE_T} \le C_L \|f^{\mathrm{in}}\|_H, \qquad
  \|\cR F\|_{\cE_T} \le C_L \|F\|_{\cF_T}.
\end{equation}

\begin{lemma}[Weighted bilinear estimate]\label{lem:bilinear}
Uniformly in $0 < T \le \infty$ and $a \ge 1$, the symmetrized nonlinearity satisfies
\begin{equation}\label{eq:bilinear-full}
  \|\cN(f, h)\|_{\cF_T}
  \le C a^{-1/4}\Bigl(\|P_{\ne} f\|_{\cE_T}\|h\|_{\cE_T}
    + \|P_{\ne} h\|_{\cE_T}\|f\|_{\cE_T}\Bigr).
\end{equation}
Moreover, $P_0 \cN(f, h)$ depends only on nonradial inputs, and whenever $c\Lambda_1 \ge 1$,
\begin{equation}\label{eq:bilinear-radial}
  \|e^\tau P_0 \cN(f, h)\|_{L^2(0,T; V_0^*)}
  + \|e^{2\tau} P_0 \cN(f, h)\|_{L^2(0,T; V_0^*)}
  \lesssim a^{-1/4}\|P_{\ne} f\|_{\cE_T}\|P_{\ne} h\|_{\cE_T}.
\end{equation}
\end{lemma}

\begin{proof}
We first work with finite angular sums. In the polar frame $\nabla = (\partial_r, r^{-1}\partial_\theta)$ preserves the angular frequency $m$ of a scalar function in each component. Hence the pair $(j, k)$ in $N(f, h)$ contributes only to $m = j + k$ in~\eqref{eq:weak-N}. By the triangle inequality $|j+k| \le |j| + |k|$ and the elementary subadditivity $(x + y)^{1/3} \le x^{1/3} + y^{1/3}$ for $x, y \ge 0$ (immediate upon cubing), the exponential weights obey $\rho_{j+k} \le \rho_j \rho_k$. The derivative falls on the test function, with $\|\nabla \bar k_{\mathrm{test}} + \frac{\xi}{4}\bar k_{\mathrm{test}}\|_H \le C\|k_{\mathrm{test}}\|_V$.

When $j \ne 0$ it is the velocity that supplies the gain. By Lemma~\ref{lem:velocity} the weighted $V_{j+k}^*$ norm of the $(j,k)$ term of $N(f,h)$ at time $\tau$ is at most
\[
  C a^{-1/4} |j|^{-3/4} \|\rho_j f_j(\tau)\|_{D_j} \|\rho_k h_k(\tau)\|_H.
\]
The suprema over $\tau \in [0, T]$ of the $h_k$ factors form an $\ell^2(\Z)$ sequence of norm at most $\|h\|_{\cE_T}$. For the velocity factors, the absolute summability required by Young's inequality $\ell^1 * \ell^2 \to \ell^2$ follows by Cauchy--Schwarz over $j \ne 0$. Thus the $\ell^2$ norm of the sum over $j \ne 0$ at time $\tau$ is at most
\[
  C a^{-1/4}\biggl(\sum_{j \ne 0} |j|^{-3/2}\biggr)^{1/2}
  \biggl(\sum_{j \ne 0} \|\rho_j f_j(\tau)\|_{D_j}^2\biggr)^{1/2} \|h\|_{\cE_T}.
\]
Because $\sum_{j \ne 0} |j|^{-3/2} < \infty$, integrating the squared norm over $[0, T]$ produces the bound $C a^{-1/4}\|P_{\ne} f\|_{\cE_T} \|h\|_{\cE_T}$.

When $j = 0$ and $k \ne 0$ we use the spatial decay of the velocity induced by the radial input. The first and third estimates in~\eqref{eq:vel-bounds} bound the weighted $V_k^*$ norm of the $(0, k)$ term at time $\tau$ by
\[
  C a^{-1/4} \|f_0(\tau)\|_H \|\rho_k h_k(\tau)\|_{D_k},
\]
whose $L^2$-in-time, $\ell^2$-in-mode norm is bounded by $C a^{-1/4}\|f_0\|_{\cE_T}\|P_{\ne} h\|_{\cE_T}$. The radial-radial pair $(0, 0)$ vanishes identically. Symmetrizing over $(f, h)$ establishes~\eqref{eq:bilinear-full}.

A radial output $m = 0$ can only come from $j = -k \ne 0$. The two input weights now give $\rho_j \rho_{-j} = e^{2c\Lambda_j \tau} \ge e^{2c\Lambda_1\tau} \ge e^{2\tau} \ge e^\tau$ whenever $c\Lambda_1 \ge 1$. This is why the $j \ne 0$ convolution bound still holds with $e^\tau$ or $e^{2\tau}$ in place of $\rho_0 = 1$, proving~\eqref{eq:bilinear-radial}. Passing from finite sums to general $f, h \in \cE_T$ follows by convergence in~\eqref{eq:ET-FT}, and~\eqref{eq:vel-interp} identifies the limit on finite intervals with the weak nonlinearity~\eqref{eq:weak-N}.
\end{proof}

\subsection{Contraction, radial decay and uniqueness}\label{subsec:proof-thm1}

The contraction argument gives enhanced decay only on the nonradial modes. To recover the full decay rate we use the extra time weight of the radial forcing, separating the lowest radial eigenspace from the rest.

\begin{proof}[Proof of Theorem~\ref{thm:nonlinear}]
We work on $[0, \infty)$ and abbreviate $\cE_\infty$ to $\cE$. For the bilinear solution operator $\cB(f, h) = \cR\cN(f, h)$, estimates~\eqref{eq:linear-SR} and~\eqref{eq:bilinear-full} give an absolute constant $K_0 \ge 1$ such that
\begin{equation}\label{eq:B-bounds}
  \|\cB(f, h)\|_{\cE} \le K_0 a^{-1/4}\|f\|_{\cE}\|h\|_{\cE}, \qquad
  \|\cB(f, f)\|_{\cE} \le K_0 a^{-1/4}\|P_{\ne} f\|_{\cE}\|f\|_{\cE}.
\end{equation}
Let $f^{\mathrm{in}} = \omega_0/(\nu g)$, so $d_0 = \|f^{\mathrm{in}}\|_H = \|\omega_0\|_X/(\sqrt{8}\pi\nu)$. The linear constants are already fixed. We may therefore choose $\nu_0 > 0$ small enough that $a = (8\pi\nu)^{-1} \ge 1$ and $c a^{1/3} \ge 1$. With $c_* \le \sqrt{8}\pi (8\pi)^{-1/4}/(8 K_0 C_L)$ we then have $d_0 \le a^{1/4}/(8 K_0 C_L)$.

For $R = 2 C_L d_0$ we have $K_0 a^{-1/4} R \le 1/4$. Consequently $\mathcal{T}(f) = \cS f^{\mathrm{in}} + \cB(f, f)$ sends the closed ball $\overline{B_{\cE}(0, R)}$ into itself with Lipschitz constant at most $2 K_0 a^{-1/4} R \le 1/2$. Iteration from $0$ produces a unique fixed point $f \in \overline{B_{\cE}(0, R)}$, which is real-valued for real initial data by conjugate symmetry. The estimate in terms of the nonradial datum alone follows by projecting onto $P_{\ne}$. Indeed, the second inequality in~\eqref{eq:B-bounds} gives $\|P_{\ne} f\|_{\cE} \le C_L\|P_{\ne} f^{\mathrm{in}}\|_H + \frac14\|P_{\ne} f\|_{\cE}$, and hence
\begin{equation}\label{eq:Pne-bound}
  \|P_{\ne} f\|_{\cE} \le 2 C_L \|P_{\ne} f^{\mathrm{in}}\|_H.
\end{equation}
By~\eqref{eq:weak-N},~\eqref{eq:vel-interp}, the moment cancellations, and density of finite angular test sums, $f$ solves the full conjugated vorticity equation in distributions on every finite interval $[0, T]$, with no equation dropped on the first harmonics $m = \pm 1$.

To obtain the sharp $e^{-\tau}$ decay of the radial mode $f_0$, put $y(\tau) = e^\tau f_0(\tau)$ and $F(\tau) = e^\tau P_0 \cN(f, f)(\tau)$. Then $y$ solves $\partial_\tau y + (A_0 - 1)y = F$. The shift leaves a zero eigenvalue. Indeed, on the moment-free radial space $H_0$, the lowest eigenvalue of $A_0$ is $1$ (the radial eigenfunction of degree $2$). Since radial eigenfunctions have even degree, the remaining eigenvalues are at least $2$, in particular $\ge 3/2$. Decomposing $y = y_{\mathrm{low}} + y_{\mathrm{high}}$ along the eigenvalue-$1$ subspace and its orthogonal complement in $H_0$, the low component solves a finite-dimensional equation with zero drift and satisfies
\[
  \|y_{\mathrm{low}}(\tau)\|_H
  \le \|y_{\mathrm{low}}(0)\|_H + C \int_0^\tau \|F(s)\|_{V_0^*}\,ds.
\]
For this integral we need time integrability, not just square integrability. Cauchy--Schwarz against $e^{-s}$ and the $e^{2s}$-weighted part of~\eqref{eq:bilinear-radial} (valid since $c\Lambda_1 \ge c a^{1/3} \ge 1$) bound it by $C a^{-1/4}\|P_{\ne} f\|_{\cE}^2 \lesssim d_0$. On the high component, $q(y_{\mathrm{high}}) - \|y_{\mathrm{high}}\|_H^2 \ge \frac13 q(y_{\mathrm{high}})$, so testing the energy identity and absorbing with~\eqref{eq:coercivity} gives
\[
  \sup_{\tau \ge 0}\|y_{\mathrm{high}}(\tau)\|_H
  \le C\bigl(\|y_{\mathrm{high}}(0)\|_H + \|F\|_{L^2(0,\infty; V_0^*)}\bigr)
  \lesssim d_0.
\]
Hence $\sup_{\tau \ge 0} e^\tau\|f_0(\tau)\|_H \lesssim d_0$. Combining this estimate with~\eqref{eq:Pne-bound}, $c\Lambda_m \ge 1$ for $m \ne 0$, and the unit conversion $W = \nu g f$ establishes~\eqref{eq:nonlinear-decay}.

It remains to prove uniqueness in $C([0, T]; H) \cap L^2(0, T; V)$. We assume neither~\eqref{eq:nonlinear-decay} nor membership in the contraction ball for the competing solution. Let $f$ and $h$ be two energy solutions on $[0, T]$ with the same initial datum, and set $z = f - h$ and $B_* = \sup_{0 \le \tau \le T}\|h(\tau)\|_H < \infty$.

We first justify testing the difference equation. On the ambient space $V$ the diffusion form is bounded. Linear advection maps $V$ boundedly to $V^*$ for fixed $a$ since $n\|f_m\|_H^2 \le \frac12(\|r f_m\|_H^2 + \|n f_m/r\|_H^2)$ and $\|B_n\| \lesssim 1$. The nonlinear term belongs to $L^2(0, T; V^*)$ by~\eqref{eq:weak-N} and~\eqref{eq:vel-interp}. Thus $\partial_\tau f, \partial_\tau h \in L^2(0, T; V^*)$. The product rule follows as in Lemma~\ref{lem:energy} with the three omitted directions restored and $q + \|\cdot\|_H^2$ as form norm. Testing against $g$ and $\xi_j g$ shows that the mass is constant and the first moments solve $p_j' = -p_j/2$, so both solutions remain moment-free and $z(\tau) \in H^\circ$.

Writing $N(f, f) - N(h, h) = N(f, z) + N(z, h)$ and applying~\eqref{eq:vel-interp} in the energy identity~\eqref{eq:energy-id} for $z$, we obtain for every $R_1 \ge 1$,
\[
  \frac12 \frac{d}{d\tau}\|z\|_H^2 + q(z)
  \le C\|z\|_V\Bigl[\bigl(\|f\|_V + R_1 B_*\bigr)\|z\|_H
    + B_* R_1^{-1/2}\|z\|_V\Bigr].
\]
Choosing $R_1 \ge 1$ large enough that $C B_* R_1^{-1/2} \le 1/100$ and absorbing the last term via~\eqref{eq:coercivity} and Young's inequality leaves $\frac{d}{d\tau}\|z\|_H^2 \le C'(\|f\|_V + R_1 B_*)^2 \|z\|_H^2$. Since $\|f\|_V^2$ is integrable on $[0, T]$, Gr\"onwall's inequality forces $z \equiv 0$.
\end{proof}

\subsection{Quadratic expansion at the origin}\label{subsec:expansion}

To test decay estimates on arbitrarily small balls we will let the amplitude tend to zero at fixed viscosity. To test the approximation radius we also need the error to be uniform as the viscosity tends to zero. Both follow by expanding $f = \cS f^{\mathrm{in}} + \cB(f, f)$ once more. For any $f^{\mathrm{in}} \in H^\circ$ of norm $d_0 \le a^{1/4}/(8 K_0 C_L)$,
\begin{equation}\label{eq:expansion}
  \|f - \cS f^{\mathrm{in}}\|_{\cE} \le C a^{-1/4} d_0^2, \qquad
  \|f - \cS f^{\mathrm{in}} - \cB(\cS f^{\mathrm{in}}, \cS f^{\mathrm{in}})\|_{\cE}
  \le C a^{-1/2} d_0^3.
\end{equation}
The first inequality follows from~\eqref{eq:B-bounds} and $\|f\|_{\cE} \le 2 C_L d_0$. In the identity $\cB(f, f) - \cB(\cS f^{\mathrm{in}}, \cS f^{\mathrm{in}}) = \cB(f - \cS f^{\mathrm{in}}, f) + \cB(\cS f^{\mathrm{in}}, f - \cS f^{\mathrm{in}})$, each term on the right contains the difference just estimated. Applying~\eqref{eq:B-bounds} with $\|f\|_{\cE} + \|\cS f^{\mathrm{in}}\|_{\cE} \le 3 C_L d_0$ gives the cubic error. All estimates use only norms and real parts, so~\eqref{eq:expansion} holds for complex data as well and identifies the linear and quadratic coefficients along real directions without invoking a separate differentiability theorem.

\section{Sharp local and global linear obstructions}\label{sec:linear-obstructions}

A packet localized in vorticity will generally induce a velocity outside its support. To test the resolvent with a localized right-hand side, we shall instead localize the streamfunction. Here and in Section~\ref{sec:quadratic-obstruction} we return to the original $f$-variables and denote by $S_m(\tau)$ the evolution generated by $-H_{\alpha,m}$ on $H_m$. Undoing the change $x = \log r$ in~\eqref{eq:Bn-log} gives, on mode $m \ne 0$ ($n = |m|$),
\[
  H_{\alpha,m} = A_m + i a m B_n, \qquad
  A_m = -\partial_r^2 - \frac1r\partial_r + \frac{m^2}{r^2} + \frac{r^2}{16} - \frac12, \qquad
  B_n f = \sigma f - g\,\sK_n(g f),
\]
where the radial Biot--Savart integral operator is
\[
  \sK_n h(r) = \frac{1}{2n}\int_0^\infty \min\Bigl(\frac{r}{s}, \frac{s}{r}\Bigr)^n h(s)\,s\,ds.
\]
Angular factors $e^{im\theta}$ are kept implicit in radial formulas, and all wave packets constructed below satisfy the zero-mass and zero-first-moment constraints in $H^\circ$.

\subsection{Persistence of an approximate eigenfunction}\label{subsec:persistence}

A small residual gives two useful estimates. It controls the distance to a rigidly rotating packet at each time and the accumulated error in the energy norm.

\begin{lemma}[Linear persistence estimate]\label{lem:persistence}
Suppose $h \in V_m$ satisfies $H_{\alpha,m} h \in H_m$ in the form sense and $\|(H_{\alpha,m} - i\lambda)h\|_H \le L_0$ for some $\lambda \in \R$. Then for all $\tau, T \ge 0$,
\begin{equation}\label{eq:persistence}
  \|S_m(\tau)h - e^{-i\lambda\tau} h\|_H \le \tau L_0, \qquad
  \int_0^T \|S_m(s)h - e^{-i\lambda s} h\|_V^2\,ds \le C T^2 L_0^2.
\end{equation}
The same inequalities hold for the adjoint semigroup $S_m^*(\tau)$ with $H_{\alpha,m} - i\lambda$ replaced by $H_{\alpha,m}^* + i\lambda$ and $e^{-i\lambda\tau}$ replaced by $e^{i\lambda\tau}$.
\end{lemma}

\begin{proof}
The difference $z(\tau) = S_m(\tau)h - e^{-i\lambda\tau} h$ vanishes at $\tau = 0$ and solves $(\partial_\tau + H_{\alpha,m})z = -e^{-i\lambda\tau}(H_{\alpha,m} - i\lambda)h$. To estimate its norm without dividing by zero we use~\eqref{eq:energy-id} with $\epsilon > 0$ to obtain $\frac{d}{d\tau}(\|z\|_H^2 + \epsilon^2)^{1/2} \le L_0$. Integration followed by $\epsilon \downarrow 0$ proves the first estimate in~\eqref{eq:persistence}. Inserting it back into~\eqref{eq:energy-id} and using~\eqref{eq:coercivity} gives $\int_0^T \|z\|_V^2\,ds \le 25\int_0^T s L_0^2\,ds = \frac{25}{2} T^2 L_0^2$. Reversing the imaginary sign gives another evolution by Lemma~\ref{lem:energy}. Pairing a forward solution with a backward solution of this equation identifies the latter evolution with $S_m^*$: the mixed product rule gives a constant pairing by self-adjointness of $A_m$ and $B_n$.
\end{proof}

\newpage
\subsection{Observation on an arbitrary annulus}\label{subsec:all-radii}

The dissipation norm fixes a length on each annulus. A packet of this width can rotate nearly rigidly for the square of that length in similarity time. The construction is uniform even when the angular frequency grows with the circulation.

\begin{theorem}[Sharp local and global linear bounds across all radii and modes]\label{thm:all-radii}
Let $a \ge 1$, $n = |m| \ge 1$, $R > 0$, $I_R = (R/2, 2R)$, and $M(r)^2 = (1 + r^{-4/3})(-r\sigma_r)$ as in Theorem~\ref{thm:linear}. Set
\[
  D^2 = 1 + R^2 + \frac{n^2}{R^2} + b^{2/3} M(R)^2, \qquad
  \lambda_R = a m \sigma(R).
\]
Then, with absolute comparison constants independent of $a, m, R$,
\begin{equation}\label{eq:local-sharp}
  \begin{split}
    \sup_{\|h\|_{H_m} = 1} \int_0^\infty \|\1_{I_R} S_m(\tau) h\|_H^2\,d\tau &\asymp D^{-2}, \\
    \sup_{\substack{F \in H_m,\ \|F\|_H = 1 \\ \supp F \subset I_R}}
    \|\1_{I_R}(H_{\alpha,m} - i\lambda_R)^{-1} F\|_H &\asymp D^{-2}.
  \end{split}
\end{equation}
The resolvent upper bound holds at every real frequency $\lambda \in \R$, and in the first supremum the lower bound already holds on $0 \le \tau \le \kappa D^{-2}$ with a unit vector supported in $I_R$ (spatial restrictions being measured in ambient $H$ without projection).

In particular, setting $R = \sqrt{\Lambda_m}$ yields smooth normalized unit vectors $h \in H_m$ satisfying
\begin{equation}\label{eq:global-packet}
  \|(H_{\alpha,m} - i\lambda_R)h\|_H \le C \Lambda_m, \qquad
  \|S_m(\tau)h\|_H \ge \frac34 \qquad (0 \le \tau \le \kappa/\Lambda_m),
\end{equation}
and consequently
\begin{equation}\label{eq:global-sharp}
  \sup_{\lambda \in \R} \|(H_{\alpha,m} - i\lambda)^{-1}\|_{H_m \to H_m} \asymp \Lambda_m^{-1},
  \qquad
  \inf\bigl\{\tau \ge 0 : \|S_m(\tau)\|_{H_m \to H_m} \le \tfrac12\bigr\} \asymp \Lambda_m^{-1}.
\end{equation}
\end{theorem}

\begin{proof}
On $I_R$, replacing $R$ by $r$ changes $D$ by at most an absolute factor, by~\eqref{eq:S-asymp}. Hence $\|\1_{I_R} v\|_H \lesssim D^{-1}\|v\|_{D_m}$ directly from~\eqref{eq:Dm-norm}, and by dual testing $\|F\|_{D_m^*} \lesssim D^{-1}\|F\|_H$ whenever $\supp F \subset I_R$. For the time integral we square the first estimate and apply~\eqref{eq:spacetime-Dm}. For the resolvent we use both estimates, one on each side of~\eqref{eq:resolvent-Dm}. This proves the upper bounds in~\eqref{eq:local-sharp}, the latter at every real frequency $\lambda$.

For the converse we want the packet and its residual to have the same localization. We prescribe the streamfunction, fixing a nonzero $\eta \in C_c^\infty(-1, 1)$ and setting
\[
  d_0 = \frac{1}{8 D}, \qquad
  I = (R - d_0, R + d_0), \qquad
  \psi(r) = \eta\Bigl(\frac{r - R}{d_0}\Bigr), \qquad
  h_0 = g^{-1}\Delta_m \psi,
\]
where $\Delta_m = \partial_r^2 + r^{-1}\partial_r - n^2/r^2$. Because $D \ge \max(R, n/R)$, we have $d_0 \le \frac18\min(R/n, R^{-1})$, so $I \subset (7R/8, 9R/8) \subset I_R$ and $|r^2 - R^2| \le 2 R d_0 + d_0^2 \le 1$ on $I$; thus $g(r)/g(R)$ and its reciprocal are bounded by absolute constants on $I$.

Restoring the angular factor $e^{im\theta}$ gives a smooth compactly supported streamfunction on $\R^2$, whose Laplacian is orthogonal to the harmonic polynomials $1, \xi_1, \xi_2$ by integration by parts, verifying $h_0 \in H_m$ including at $n = 1$. The radial Laplace equation and the boundary conditions at both ends give $\sK_n(g h_0) = -\psi$. Thus even the nonlocal term $g\sK_n(g h_0)$ is supported in $I \subset I_R$.

Measuring radial norms in $L^2(r\,dr)$, rescaling $\eta$ on $I \subset (7R/8, 9R/8)$ gives $\|\partial_r^j \psi\| \le C_j d_0^{-j}\|\psi\|$ for $0 \le j \le 4$ and $\|\psi'\| \ge c d_0^{-1}\|\psi\|$ because $\eta$ is nonconstant. Hence
\[
  \|\Delta_m \psi\|\,\|\psi\|
  \ge -\langle \Delta_m \psi, \psi\rangle
  = \|\psi'\|^2 + \|n\psi/r\|^2
  \ge c^2 d_0^{-2}\|\psi\|^2.
\]
For the corresponding upper bounds we differentiate at most twice. For $0 \le j \le 2$ we have $\|\partial_r^j \Delta_m \psi\| \lesssim D^{2+j}\|\psi\|$. Indeed, the $i$-th derivatives ($i \le 2$) of $r^{-1}$ and $n^2 r^{-2}$ on $I$ are bounded by $C D^{1+i}$ and $C D^{2+i}$ (using $n/R \le D$), while those of $g^{-1}$ are bounded by $C D^i/g(R)$ (using $R \le D$ and $D \ge 1$). Therefore,
\[
  \|h_0\| \gtrsim D^2 \|\psi\|/g(R), \qquad
  \|\partial_r^j h_0\| \lesssim D^j \|h_0\| \ (0 \le j \le 2), \qquad
  \|A_m h_0\| \lesssim D^2 \|h_0\|.
\]

To control the rotation-frequency variation across $I$,~\eqref{eq:S-asymp} gives $\sup_I |\sigma_r| \lesssim M(R)^3$ (both sides being comparable to $R$ for $R \le 1$ and to $R^{-3}$ for $R \ge 1$). Hence
\[
  b \sup_{r \in I} |\sigma(r) - \sigma(R)|
  \lesssim \frac{b M(R)^3}{D}
  = \frac{(b^{2/3} M(R)^2)^{3/2}}{D}
  \le D^2.
\]
For the nonlocal contribution, we have
\[
  \frac{b\|g \sK_n(g h_0)\|}{\|h_0\|}
  \lesssim b g(R)^2 D^{-2}
  \lesssim D^2,
\]
where for $R \le 1$ the last inequality follows from $D^4 \gtrsim b$ in~\eqref{eq:db-lower}. For $R \ge 1$ we use $D \gtrsim b^{1/3}/R$ together with $b^{-1/3} R^4 e^{-R^2/4} \lesssim 1$.

Setting $h = h_0/\|h_0\| \in H_m$, we obtain $\|(H_{\alpha,m} - i\lambda_R)h\|_H \le C_0 D^2$. The residual is supported in $I \subset I_R$, belongs to $H_m$ by invariance, and is nonzero by~\eqref{eq:coercivity}. Normalizing this residual as $F$ gives the second lower bound in~\eqref{eq:local-sharp}. For the first, Lemma~\ref{lem:persistence} gives $\|\1_{I_R} S_m(\tau)h\|_H \ge 3/4$ for $0 \le \tau \le (4 C_0 D^2)^{-1}$.

Finally, taking $R = \sqrt{\Lambda_m} \ge 1$ yields $n^2/R^2 \le \Lambda_m$ and $b^{2/3} M(R)^2 \lesssim b^{2/3}/R^2 \le \Lambda_m$, so $D^2 \asymp \Lambda_m$. This establishes~\eqref{eq:global-packet} and the lower bounds in~\eqref{eq:global-sharp} (choosing the smaller admissible $\kappa > 0$). The matching upper bounds in~\eqref{eq:global-sharp} follow from~\eqref{eq:global-resolvent-upper} and~\eqref{eq:spacetime-Dm} at $\tau = \log(2\max(C_{\mathrm{lin}}, 1))/(c\Lambda_m)$.
\end{proof}

At fixed $m \ne 0$, the local inverse observation time $D^2$ takes the order $b^{2/3}$ at $R = 1$, $b^{1/2}$ at the core width $R = b^{-1/4}$, and $b^{1/3}$ at the outer balance radius $R = b^{1/6}$ (matching the large-radius first-mode construction in~\cite[\S4.4]{LWZ20}). Thus a local turnover-time scale $b^{-2/3}$ at order-one radii coexists naturally with the slower global scale $b^{-1/3}$.

\begin{corollary}[Necessity of the uniform nonlinear decay rate]\label{cor:nonlinear-rate}
Fix $m \ne 0$. Suppose that for all sufficiently large $a$, on each normalized ball $\|W(0)\|_X \le r_a$ of some positive radius $r_a > 0$ (possibly decaying arbitrarily fast as $a \to \infty$), the nonlinear solution satisfies
\begin{equation}\label{eq:hyp-rate}
  \|P_m W(\tau)\|_X \le C_* e^{-\mu_m(a)\tau} \|W(0)\|_X
\end{equation}
for all real moment-free data and all $\tau \ge 0$ (or merely through $\tau = \kappa/\Lambda_m$), with a constant $C_*$ independent of $a$. Then $\mu_m(a) \lesssim_{C_*} \Lambda_m$. Similarly, if~\eqref{eq:hyp-rate} holds with $e^{-\gamma_m(a) t}$ in physical time, then $\gamma_m(a) \lesssim_{C_*} \nu\Lambda_m$.
\end{corollary}

\begin{proof}
Let $h \in H_m$ (including its angular factor $e^{im\theta}$) be the unit vector from~\eqref{eq:global-packet} and consider the real datum $f^{\mathrm{in}} = \epsilon(h + \bar h)$, which has $\|f^{\mathrm{in}}\|_H = \sqrt{2}\epsilon$. We keep $a$ and $m \ne 0$ fixed. As $\epsilon \downarrow 0$, the physical datum eventually lies both within the radius $r_a$ and in the ball of Theorem~\ref{thm:nonlinear}, however small the former may be. Thus~\eqref{eq:expansion} gives $\epsilon^{-1} P_m f(\tau) \to S_m(\tau)h$. Evaluating~\eqref{eq:hyp-rate} at $\tau = \kappa/\Lambda_m$ and invoking~\eqref{eq:global-packet} gives $\frac34 \le \sqrt{2} C_* e^{-\mu_m(a)\kappa/\Lambda_m}$, proving $\mu_m(a) \lesssim_{C_*} \Lambda_m$. The physical-time statement follows from $t = (e^\tau - 1)/\nu \ge \tau/\nu$. Hence the $\tau$-rate in Theorem~\ref{thm:nonlinear} is optimal up to constants. In particular, a physical rate $\nu^{1/3}|m|^{2/3}$ is impossible at fixed $m \ne 0$ regardless of the smallness threshold.
\end{proof}

\subsection{Critical point at the vortex core}\label{subsec:core}

The preceding global obstruction uses a packet far from the centre. Restricting the observation to $r \le 1$ removes that packet but does not restore the passive-scalar rate. The quadratic flattening $1 - \sigma(r) \sim r^2/8$ at the origin still permits slower decay than $\nu^{1/3}|m|^{2/3}$.

\begin{lemma}[Core critical-point wave packets]\label{lem:core-packet}
Fix $m \ne 0$, set $\ell = a^{-1/4}$, and let $P \in C_c^\infty(1, 2)$ be a fixed profile satisfying $\int_1^2 s^2 P(s)\,ds = 0$ when $|m| = 1$. Then for $a \ge 1$, the packet
\[
  h_\ell(r, \theta) = g(r)^{-1} \ell^{-1} P(r/\ell) e^{im\theta}
\]
belongs to $H_m$ and satisfies
\begin{equation}\label{eq:core-packet-est}
  \|h_\ell\|_H \asymp_P 1 \ (P \ne 0), \qquad
  \|h_\ell\|_V \lesssim_{P,m} \ell^{-1}, \qquad
  \|(H_{\alpha,m} - i a m) h_\ell\|_H \lesssim_{P,m} \ell^{-2}.
\end{equation}
The same residual estimate holds for $H_{\alpha,m}^* + i a m$.
\end{lemma}

\begin{proof}
For $|m| = 1$ the condition $\int s^2 P(s)\,ds = 0$ is precisely the first-moment constraint on $g h_\ell$. After the change $r = \ell s$ in $r\,dr$, the factors $g^{\pm 1}$ and their first two derivatives are uniformly bounded on $\ell < r < 2\ell$. Each radial derivative of the profile or factor $r^{-1}$ costs at most $C/\ell$. This gives the first two estimates in~\eqref{eq:core-packet-est} and $\|A_m h_\ell\|_H \lesssim_{P,m} \ell^{-2}$.

For the inviscid operator, $\sigma(r) = \int_0^1 e^{-s r^2/4}\,ds$ implies $0 \le 1 - \sigma(r) \le r^2/8$, so $\|(1 - \sigma)h_\ell\|_H \lesssim_P \ell^2$. The nonlocal term requires a separate check at the first harmonic. We have $|\sK_n(g h_\ell)(r)| \lesssim_P \ell$ on $r \le 2\ell$, while for $r > 2\ell$ we have $|\sK_n(g h_\ell)(r)| \lesssim_P \ell(2\ell/r)^n$ when $n \ge 2$ and $\sK_1(g h_\ell)(r) = 0$ identically when $n = 1$ by the moment condition. We square and integrate on $r \le 2\ell$ and $r > 2\ell$ separately. Since $\int_1^\infty s^{1 - 2n}\,ds < \infty$ for $n \ge 2$, we obtain $\|g\sK_n(g h_\ell)\|_H \lesssim_P \ell^2$. Hence $\|(B_n - 1)h_\ell\|_H \lesssim_P \ell^2$, and since $a\ell^2 = \ell^{-2}$, we obtain $\|(H_{\alpha,m} - i a m)h_\ell\|_H \lesssim_{P,m} \ell^{-2}$. The bounds are insensitive to the sign of the imaginary term and therefore hold equally for $H_{\alpha,m}^* + i a m$.
\end{proof}

A concrete admissible profile is $P = \Delta_m F$ for any nonzero $F \in C_c^\infty(1, 2)$; integrating $s\Delta_m F$ against $\bar F$ shows $P \ne 0$, and for $n = 1$, two integrations by parts verify $\int_1^2 s^2 \Delta_1 F(s)\,ds = 0$.

\begin{theorem}[Sharp interior observation time and obstruction to faster core decay]\label{thm:core-obstruction}
For every fixed $m \ne 0$ and all sufficiently large $a$,
\begin{equation}\label{eq:interior-obs}
  \sup_{\|h\|_{H_m} = 1} \int_0^\infty \|\1_{r \le 1} S_m(\tau) h\|_H^2\,d\tau
  \asymp_m a^{-1/2}.
\end{equation}
Moreover, for any fixed $m \ne 0$, no physical decay bound of the form $C \nu^{-N} e^{-c\nu^{1/3}|m|^{2/3} t}$ with $c > 0$ and fixed $N \ge 0$ can hold uniformly for small viscosities on any family of positive viscosity-dependent balls, even for real data supported inside the unit disk, measured in Gaussian $L^2$ or weighted $H^1$ ($\|w\|_X + \|\nabla w\|_X$), and even when only local $L^2$ decay on the unit disk is required. The same impossibility holds for any fixed spatial weights bounded above on the unit disk for the input and bounded below by a positive constant there for the output.
\end{theorem}

\begin{proof}
The upper bound in~\eqref{eq:interior-obs} follows from~\eqref{eq:spacetime-Dm} and the core estimate $d_b(r) \gtrsim b^{1/4}$ in~\eqref{eq:db-lower}. For the reverse bound we normalize $h_\ell$ from Lemma~\ref{lem:core-packet} (with $P = \Delta_m F$) to unit $H$-norm. Once $\ell \le 1/2$, $\supp h_\ell \subset \{r \le 1\}$, and Lemmas~\ref{lem:persistence} and~\ref{lem:core-packet} yield a constant $\kappa_m > 0$ such that $\|\1_{\ell < r < 2\ell} S_m(\tau) h_\ell\|_H \ge 3/4$ for $0 \le \tau \le \kappa_m \ell^2$. Integrating over $[0, \kappa_m \ell^2]$ establishes the lower bound in~\eqref{eq:interior-obs}.

We now fix the viscosity and use the real initial datum $W(0) = \nu \epsilon g(h_\ell + \bar h_\ell)$. Its weighted $H^1$ norm is at most $C_m \nu \epsilon / \ell$, so the amplitude can be chosen to lie in any prescribed positive ball. By~\eqref{eq:expansion} and the positive lower bound on $g$ over $r \le 1$, for all sufficiently small $\epsilon > 0$ the $m$-th mode of $W$ at $\tau = \kappa_m \ell^2$ has disk $L^2$ norm at least $c_m \nu \epsilon$. The lower bound in fact holds on the packet annulus. It therefore persists, up to fixed constants, for the physical vorticity $\omega(t)$ on the physical unit disk because $L = e^{\tau/2} \to 1$, $2 L \ell < 1$ for large $a$, and the $L^2$ rescaling factor is $L^{-1}$.

The elapsed physical time satisfies $t = (e^\tau - 1)/\nu \ge \kappa_m \ell^2 / \nu = \kappa_m \sqrt{8\pi}\,\nu^{-1/2}$. Any bound of the form $C \nu^{-N} e^{-c\nu^{1/3}|m|^{2/3} t}$ would therefore force
\[
  c_m \ell \le C_m' \nu^{-N} \exp\bigl(-c_m' \nu^{-1/6}\bigr),
\]
which fails for small $\nu$ since $\ell = (8\pi\nu)^{1/4}$. The same argument rules out this exponential rate on the clock $\tau/\nu$, and likewise rules out bounds carrying a fixed polynomial factor of the data radius on the right-hand side over polynomial smallness balls (choosing $\epsilon = \nu^J$ with $J$ sufficiently large keeps the quadratic remainder $O(a^{-1/4}\nu^J)$ in~\eqref{eq:expansion} subordinate).
\end{proof}

\section{Sharp lower bound for the quadratic solution operator}\label{sec:quadratic-obstruction}

The upper bound for the quadratic term would not by itself explain the exponent $3/4$ in Theorem~\ref{thm:nonlinear}. A large instantaneous interaction might average to zero as the inputs rotate. We choose the output mode so that its rotation cancels the two input phases in a backward pairing.

\subsection{A resonant \texorpdfstring{$2 + 2 \to 4$}{2+2->4} core interaction}\label{subsec:quadratic}

We measure the response of the exact linear flow, including the evolution after the interaction. For moment-free $h, k \in H^\circ$ we write
\[
  \cQ_a(h, k) = \cB(\cS h, \cS k)
\]
for the quadratic coefficient in~\eqref{eq:expansion}, with the notation of~\eqref{eq:linear-SR} and~\eqref{eq:B-bounds}.

\begin{theorem}[Sharp bilinear threshold]\label{thm:quadratic}
For all sufficiently large $a$, with absolute comparison constants,
\begin{equation}\label{eq:quadratic-sharp}
  \sup_{\substack{h\text{ real},\ \|h\|_H = 1 \\ h = P_2 h + P_{-2} h}}
  \sup_{\tau \ge 0} \|P_4 \cQ_a(h, h)(\tau)\|_H
  \asymp \|\cQ_a\|_{H^\circ \times H^\circ \to \cE_\infty}
  \asymp a^{-1/4}.
\end{equation}
The lower bound is attained at $\tau = \delta a^{-1/2}$ for a single fixed constant $\delta > 0$, with smooth input vorticities supported in the annulus $a^{-1/4} < r < 2 a^{-1/4}$.
\end{theorem}

\begin{proof}
Estimates~\eqref{eq:linear-SR} and~\eqref{eq:B-bounds} give the upper bound. The operator norm dominates the first supremum since $\rho_m(\tau)$ in~\eqref{eq:ET-FT} is at least $1$.

For the reverse bound we first arrange that the instantaneous interaction does not vanish. We choose a real streamfunction profile $F \in C_c^\infty(1, 2)$ equal to $s^3$ on $[4/3, 5/3]$, put $P(s) = \Delta_2 F(s) = F''(s) + s^{-1}F'(s) - 4 s^{-2} F(s)$, and denote the resulting interaction profile by
\[
  J(s) = -\frac{2i}{s}\bigl(F'(s) P(s) - F(s) P'(s)\bigr).
\]
On $[4/3, 5/3]$ we have $P(s) = 5s$ and $J(s) = -20i s^2$, so $c_J = \int_1^2 |J(s)|^2 s\,ds > 0$. With $\ell = a^{-1/4}$ we take a mode-$2$ input and a mode-$4$ test function,
\[
  h(r, \theta) = g(r)^{-1} \ell^{-1} P(r/\ell) e^{2i\theta}, \qquad
  k(r, \theta) = g(r)^{-1} \ell^{-1} J(r/\ell) e^{4i\theta},
\]
whose $H$-norms are bounded above and below by fixed positive constants. The streamfunction of $g h$ is exactly $\ell F(r/\ell) e^{2i\theta}$ by the modal Laplace equation and the boundary conditions at both ends. Its radial and tangential velocity coefficients are therefore $-2i F(s)/s$ and $F'(s)$, respectively, where $s = r/\ell$. Substitution in $N(h, h) = -g^{-1} v[g h]\cdot\nabla(g h)$ and pairing with $k$ give
\begin{equation}\label{eq:pairing-exact}
  N(h, h) = g^{-1} \ell^{-2} J(r/\ell) e^{4i\theta}, \qquad
  \langle N(h, h), k\rangle
  = \ell^{-1}\int_1^2 g(\ell s)^{-2} |J(s)|^2 s\,ds
  \ge \frac{c_J}{\ell}.
\end{equation}

We next estimate the error made by rotating the input rigidly. Let $u(s) = S_2(s) h$ and $u_0(s) = e^{-2i a s} h$, where $s$ now denotes similarity time. The response $Y = \cQ_a(h, h)$ has only the mode $m = 4$. For $\tau_* = \delta\ell^2$ with $0 < \delta \le 1$, the energy identity~\eqref{eq:energy-id} and Lemmas~\ref{lem:persistence} and~\ref{lem:core-packet} give, uniformly on $[0, \tau_*]$,
\[
  \|u(s)\|_H + \|u_0(s)\|_H \le C, \qquad
  \|u(s) - u_0(s)\|_H \le C\delta.
\]
Here the choice $n = 2$ matters. By the unweighted bound $\|v_2\|_\infty \lesssim \|f_2\|_H$ of Lemma~\ref{lem:velocity}, we can estimate the difference in the weak form~\eqref{eq:weak-N} without differentiating either input:
\begin{equation}\label{eq:N-diff}
  \|N(u, u)\|_{V_4^*} \le C, \qquad
  \|N(u, u) - N(u_0, u_0)\|_{V_4^*} \le C\delta
  \qquad (0 \le s \le \tau_*).
\end{equation}
Testing $(\partial_s + H_{\alpha,4})Y = N(u, u)$ with $Y$ in~\eqref{eq:energy-id} and absorbing half of the coercive form~\eqref{eq:coercivity}, we obtain $\sup_{0 \le s \le \tau_*}\|Y(s)\|_H \le C\sqrt{\tau_*}$. This controls the error in the backward equation below.

We pair the equation for $Y$ with $k_s = e^{4i a(\tau_* - s)} k$. This test function rotates backwards at the output frequency and satisfies
\[
  \|\partial_s k_s - H_{\alpha,4}^* k_s\|_H
  = \|(H_{\alpha,4}^* + 4 i a)k\|_H
  \le C \ell^{-2}
\]
by Lemma~\ref{lem:core-packet}. Because $Y(0) = 0$, the mixed product rule yields
\[
  \langle Y(\tau_*), k\rangle
  = \int_0^{\tau_*} \langle N(u(s), u(s)), k_s\rangle\,ds
  + \int_0^{\tau_*} \langle Y(s), \partial_s k_s - H_{\alpha,4}^* k_s\rangle\,ds.
\]
The second integral has modulus at most $C \tau_*^{3/2} \ell^{-2} = C \delta^{3/2}\ell$. In the first integral,~\eqref{eq:N-diff} and $\|k\|_V \lesssim \ell^{-1}$ from Lemma~\ref{lem:core-packet} show that replacing $N(u, u)$ by $N(u_0, u_0)$ costs at most $C\delta \tau_* / \ell = C\delta^2\ell$.

It remains to evaluate the main term. For $u_0(s) = e^{-2i a s} h$, bilinearity gives the phase $e^{-4i a s}$. Conjugation of $k_s$ in the pairing contributes $e^{-4i a(\tau_* - s)}$. The integrand is thus constant in time, equal to $e^{-4i a\tau_*}\langle N(h, h), k\rangle$, and by~\eqref{eq:pairing-exact} the integral has modulus at least $c_J \tau_*/\ell = c_J \delta \ell$. In the ratio of either error to the main term the packet width cancels. We can therefore fix $\delta \in (0, 1]$ independently of the circulation so that $C(\delta^{1/2} + \delta) \le c_J/2$. This gives $|\langle Y(\tau_*), k\rangle| \ge \frac12 c_J \delta \ell$ and hence $\|Y(\tau_*)\|_H \gtrsim \ell = a^{-1/4}$ by Cauchy--Schwarz.

For the real unit vector $h_{\mathrm{real}} = (h + \bar h)/(\sqrt{2}\|h\|_H)$ the conjugate mode cannot cancel this contribution. Only the pair $(2, 2)$ reaches mode $4$, and the normalization multiplies the bound by $(2\|h\|_H^2)^{-1}$, uniformly bounded away from zero.
\end{proof}

\subsection{Sharpness of the \texorpdfstring{$\nu^{3/4}$}{3/4-power} perturbative radius}\label{subsec:sharp-radius}

The preceding estimate is in similarity units. To state its consequence for the physical amplitude, let $\Phi_\nu(w_0)$ be the trajectory $W(\tau)$ with initial vorticity $w_0 \in X$ satisfying the moment conditions in~\eqref{eq:data-smallness}. Write $S_\nu^X w_0 = g\,\cS(w_0/g)$ for the linear evolution and $\|Z\|_{\cY} = \sup_{\tau \ge 0}\|Z(\tau)\|_X$. On this normalized data space the physical quadratic coefficient is
\[
  Q_\nu^X(w_0, w_1) = \nu^{-1} g\,\cQ_a(w_0/g, w_1/g).
\]
The conversions $\nu^{-1} a^{-1/4} = (8\pi)^{1/4}\nu^{-3/4}$ and $\nu^{-2} a^{-1/2} = (8\pi)^{1/2}\nu^{-3/2}$ account for the different powers of the viscosity in the two terms below. Absorbing the fixed $X$-to-$H$ factor $\sqrt{8}\pi$, we obtain from~\eqref{eq:expansion} and Theorem~\ref{thm:quadratic}
\begin{equation}\label{eq:phys-quadratic}
  \begin{split}
    \|Q_\nu^X\|_{X \times X \to \cY} &\asymp \nu^{-3/4}, \\
    \|\Phi_\nu(w_0) - S_\nu^X w_0 - Q_\nu^X(w_0, w_0)\|_{\cY}
    &\le C \nu^{-3/2}\|w_0\|_X^3
    \qquad (\|w_0\|_X \le c_*\nu^{3/4}),
  \end{split}
\end{equation}
with the lower bound already attained on real diagonal inputs tested in angular mode $4$.

\begin{corollary}[Sharp perturbative approximation radius]\label{cor:sharp-radius}
For a family of radii $R_\nu > 0$, consider the uniform quadratic approximation estimate
\begin{equation}\label{eq:quad-approx}
  \|\Phi_\nu(w_0) - S_\nu^X w_0\|_{\cY}
  \le C\,\frac{\|w_0\|_X^2}{R_\nu},
  \qquad \|w_0\|_X \le R_\nu.
\end{equation}
Estimate~\eqref{eq:quad-approx} holds for $R_\nu = c_*\nu^{3/4}$. Conversely, if~\eqref{eq:quad-approx} holds for all sufficiently small $\nu > 0$ with a $\nu$-independent constant $C$, then $R_\nu = O(\nu^{3/4})$. Moreover, the relative error $\|\Phi_\nu(w_0) - S_\nu^X w_0\|_{\cY}/\|w_0\|_X$ tends uniformly to zero on balls of radius $R_\nu$ as $\nu \to 0$ if and only if $R_\nu = o(\nu^{3/4})$ (whenever the flow is defined on those balls).
\end{corollary}

\begin{proof}
Sufficiency follows from~\eqref{eq:phys-quadratic}. For necessity we first hold the viscosity fixed. In~\eqref{eq:quad-approx} we take $\epsilon$ times a real unit vector from Theorem~\ref{thm:quadratic}, normalized in $X$. Dividing by $\epsilon^2$ and letting $\epsilon \downarrow 0$ at fixed $\nu$ removes the cubic remainder. By~\eqref{eq:phys-quadratic} we obtain $c\nu^{-3/4} \le C/R_\nu$ and hence $R_\nu = O(\nu^{3/4})$.

For relative error the order of the choices is different. Suppose $R_\nu/\nu^{3/4} \ge d > 0$ along a sequence of viscosities. We use $\eta\nu^{3/4}$ times the same real unit vectors, where $0 < \eta \le \min(d, c_*)$. By~\eqref{eq:phys-quadratic} the relative error is at least $c\eta - C\eta^2$. Choosing $\eta > 0$ sufficiently small once and for all makes this lower bound positive along the sequence, even if the flow is known only on the prescribed balls.
\end{proof}

\begin{remark}[Scope of the threshold characterization]
Theorem~\ref{thm:nonlinear} and Corollary~\ref{cor:sharp-radius} identify $3/4$ as the threshold exponent for a quadratic error bound relative to the data scale. A large response in mode $4$ does not preclude cancellation by higher order terms at larger amplitudes. The largest radius for which real solutions remain uniformly bounded in $\cY$ relative to $\|w_0\|_X$ is unknown.
\end{remark}

\paragraph{Checks on the formulas.}
The accompanying script \texttt{verify.py} uses only the Python standard library. Its $10$ groups of tests include seven exact checks: the series for $\sigma, S, J$ through degree $36$, oscillator conjugation and eigenvalues, finite triangular transforms, positivity of the cleared symbol for $2/3 + \widehat{R}_n^-(\eta)$ by Newton differences for integers $n \ge 2$, the powers in the scale balances, angular subadditivity and the $2 + 2 \to 4$ interaction, and the local packet bounds and radial Green primitives.

The other three groups use quadrature. The first tests $J = r^2 S$, $T\phi = 0$, $B_1\phi = 0$, the isometry $\|Tu\| = \|u\|$ on a moment-free input and $T^*\sigma T = B_1$. The second compares the cutoff commutator with numerical differentiation of $U_t C_n U_{-t}$ using RK4, and tests $R_n \to R_n^-$ and $b^{1/2} I_b \to 3\pi/2$ at large scale separation. The third compares the Biot--Savart evaluation of~\eqref{eq:weak-N} with~\eqref{eq:pairing-exact} at several widths $\ell$. These finite tests do not replace the analytic proofs.

\section*{Author Contributions and Use of AI}
\addcontentsline{toc}{section}{Author Contributions and Use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}